\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem*{model}{Model}
\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Sound speeds in a driven gas of potassium atoms}
\author{Codex 6.3 and Teo 2.2}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study sound in a planar Bose gas by allowing the polarization of vortex pairs to depend nonlinearly on the relative velocity of the 2 fluids. For a distribution of relaxation times the linear spectrum determines the correlation of the squared phase speed with its reciprocal. We obtain a variance bound for approximation by a single time. In the resulting driven system the linear absorption has at most $2$ maxima and exactly $6$ noiseless readings suffice to recover the linear parameters with unknown detector gain. We give a sign test for the motion of the peaks and prove that a second peak can appear at arbitrarily weak coupling. For potassium-39 we examine the scales of the diffusion and the drive, including a displacement bound that limits the use of the model at larger forces.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How hard can we push a gas in order to measure the speed of sound? Imagine a flat box filled with potassium atoms. We tilt the box first one way and then the other, and watch the center of mass of the cloud. At a suitable temperature we can find 2 frequencies at which the cloud responds particularly well. If we now double the force, will we find the same 2 frequencies?

There is a good reason for asking this question about potassium. In the Cambridge experiment of Christodoulou, Ga{\l}ka, Dogra, Lopes, Schmitt and Hadzibabic~\cite{Cam}, the atoms were $^{39}{\rm K}$, and the tilt was produced by a magnetic field gradient. The authors report no discernible change in their dimensionless results on varying the force by a factor of 3. The wave number also varied by about $50\%$ across these measurements.

Singh and Mathey~\cite{SM} increased the tilt in a simulation well below the transition. The lower fitted frequency eventually fell. A higher resonance became visible and its fitted frequency rose. They attribute the shifts to a decrease in the superfluid density and an increase in the normal density under stronger probing. Can one mechanism account for both the appearance of the second peak and the separation of the frequencies?

Our interest in sound comes from the work of Hawking~\cite{H} and Unruh~\cite{U}, and from the experiments on acoustic horizons in atomic gases~\cite{Lahav,S}. In order to compare a flow velocity with the speed of sound one must first decide which velocity to use. We have studied this problem for rubidium~\cite{AL}, cesium~\cite{LA} and sodium~\cite{CL}. With potassium a difficulty arises even in a gas at rest. The velocity inferred from a resonance can depend on the way we excite the gas.

Our starting point is Landau's 2-fluid theory~\cite{Landau} on the superfluid side of the Berezinskii-Kosterlitz-Thouless transition~\cite{BKT,KT}. A bound vortex pair takes time to respond when the relative velocity of the 2 fluids changes. In the theory of Wu, Zhang and Zhai~\cite{WZZ} this delay makes the superfluid density depend on frequency.

Motivated by the simulations of Singh and Mathey~\cite{SM}, we propose a nonlinear reduction of the theory of Wu, Zhang and Zhai. We keep a single relaxation time $\tau$ for the bound pairs and allow their polarization to depend nonlinearly on the relative velocity.

\begin{model}
For a fixed wave number $k>0$, let $x$ be the mass displacement, $y$ a scaled relative displacement and $p$ the polarization in velocity units. Under a periodic force we take
\[
 \begin{aligned}
 \ddot x+ax+by&=F\cos\omega t,\\
 \ddot y+bx+cy+\alpha\dot p&=0,\\
 \tau\dot p+p-\gamma p^3+\gamma^2p^5&=\dot y.
 \end{aligned}
\]
Here $a,b,c,\alpha,\tau,\gamma$ are positive with $ac>b^2$, $F$ is the acceleration amplitude and $\omega>0$ is the driving frequency.
\end{model}

Setting $\gamma=0$ gives our single relaxation time approximation to the linear response of~\cite{WZZ}. The nonlinear terms are our constitutive assumption. The cubic term increases the polarization for a small steady input. The term of degree 5 keeps the energy strictly convex.

Write $\mathcal A_F(\omega)$ for the coefficient of $\sin\omega t$ in $x$, divided by $F$, on the periodic solution near rest. Its limit as $F\to0$ is denoted by $\mathcal A_0$. We locate peaks by maximizing the total absorption locally. When both are present the upper and lower frequencies divided by $k$ give the apparent first and second sound speeds, respectively.

\begin{introthm}
For the above equations the linear response $\mathcal A_0$ has either $1$ or $2$ local maxima on the positive half-line. Both possibilities occur. There are at most $3$ positive stationary points, counted with multiplicity.
\end{introthm}

Even a single peak can carry information about both fluids. We use the squared phase speed as a random variable and write $Corr$ for the Pearson correlation coefficient.

\begin{introthm}
Let $X$ have density $k^2\mathcal A_0(k\sqrt{x})/\pi$ on $x>0$. This density has mass $1$ and
\[
 Corr(X,1/X)=-\frac{1}{\sqrt{1+\alpha}}.
\]
The identity holds also for the full distribution of pair times in Theorem $2.4$. In the single time model any $6$ exact readings of the linear absorption at distinct positive frequencies determine $a,b,c,\alpha,\tau$ even with an unknown common gain. With such a gain $5$ readings never suffice.
\end{introthm}

Before coupling to the polarization, the squared frequencies $\Omega_-^2<\Omega_+^2$ are the eigenvalues of the matrix with rows $(a,b)$ and $(b,c)$.

\begin{introthm}
Suppose that $\Omega_-<1/\tau<\Omega_+$. For all sufficiently small $\alpha>0$ there are $2$ simple linear peaks. At $F=0$ the derivatives of their frequencies with respect to $F^2$ are strictly negative for the lower peak and strictly positive for the upper peak.
\end{introthm}

We give a sign test for arbitrary $\alpha$. What if only one peak is visible at first?

\begin{introthm}
For arbitrarily small $\alpha>0$ there are parameters with $ac>b^2$ for which increasing the force creates a second peak. The original maximum moves down in frequency and the new maximum moves up. The new maximum and its adjacent minimum separate to leading order as a positive constant times $\sqrt{F^2-F_*^2}$, where the threshold $F_*>0$ can be made arbitrarily small.
\end{introthm}

Singh and Mathey~\cite{SM} fit individual resonances. We study maxima of the total response. We recover the directions of the shifts, but their size in potassium remains open. At the experimental drive our illustrative parameters violate a density constraint.

The paper is organized as follows. In Sections 1-3 we derive the equations and study periodic forcing. Sections 4 and 5 deal with spectral moments, reconstruction and the number of peaks. In Sections 6 and 7 we follow the motion of the peaks and the appearance of a new one. Sections 8-10 return to potassium. We estimate the physical scales, check the weak forcing predictions and examine the limits of the model at larger forces.

\medskip
\noindent{\em Acknowledgments.} We thank Claude for suggesting the spectral approach and the tests at larger forces.

\section{Sound in a planar superfluid}

Consider a uniform gas of atoms of mass $m$ in the plane, at temperature $T>0$. Denote by $n$ its number density per unit area and by $\rho=mn$ its mass density. We use $P$ for pressure, $\bar s$ for entropy per unit mass and $c_v=T(\partial \bar s/\partial T)_\rho$ for specific heat per unit mass. The 2 thermodynamic derivatives of interest are
\[
 A=\left(\frac{\partial P}{\partial\rho}\right)_{\bar s}
   =\frac{1}{\rho\kappa_{\rm ad}},\qquad
 C=\left(\frac{\partial P}{\partial\rho}\right)_T
   =\frac{1}{\rho\kappa_T}.
\]
We assume $A>C>0$. In particular the density and temperature oscillations are coupled. Put $P_T=(\partial P/\partial T)_\rho$. The differential of the free energy per unit mass gives
\[
 d\bar s=\frac{c_v}{T}\,dT-\frac{P_T}{\rho^2}\,d\rho,\qquad
 A-C=\frac{TP_T^2}{\rho^2 c_v}.
\]
All thermodynamic coefficients in what follows are evaluated at the same equilibrium state.

We recall the derivation of the response, in order to specify which entry of the resolvent is measured. In Landau's equations~\cite{Landau} let $\rho_s,\rho_n$ be the superfluid and normal densities, and $v_s,v_n$ the corresponding longitudinal velocities. Put $j=\rho_s v_s+\rho_n v_n$. For an applied potential $U$ per unit mass the linearized equations in a coordinate $z$ read
\[
 \begin{aligned}
 \partial_t\delta\rho&=-\partial_z j,&
 \partial_t j&=-\partial_z\delta P-\rho\,\partial_z U,\\
 \partial_t\delta(\rho\bar s)&=-\rho\bar s\,\partial_z v_n,&
 \partial_t v_s&=-\partial_z(\delta P/\rho-\bar s\,\delta T+U).
 \end{aligned}
\]
The term $-\bar s\,\delta T$ comes from the variation of the chemical potential per unit mass. For a harmonic excitation we use the convention $e^{ikz-i\omega t}$ and put $u=\omega^2/k^2$.

\begin{prop}
Suppose $\rho_s+\rho_n=\rho$ and put $\beta=(T\bar s^2/c_v)\rho_s/\rho_n$. The density response, wherever its denominator is nonzero, is
\[
 \frac{\delta\rho}{U}=\rho\,\frac{u-\beta}{u^2-(A+\beta)u+C\beta}.
\]
The same calculation holds at fixed frequency if the ratio of the densities is replaced by a complex response coefficient.
\end{prop}

\begin{proof}
Mass and momentum conservation give $u\delta\rho=\delta P+\rho U$. Subtracting $\bar s$ times the continuity equation from the entropy equation gives $\partial_t\delta\bar s=-\bar s\,\partial_z(v_n-j/\rho)$. On the other hand
\[
 \partial_t(v_n-j/\rho)=
 \frac{\rho_s}{\rho_n}\partial_t(j/\rho-v_s)
 =-\frac{\rho_s}{\rho_n}\bar s\,\partial_z\delta T.
\]
Consequently $u\delta\bar s=(\rho_s/\rho_n)\bar s^2\delta T$. Substituting the thermodynamic differentials gives the system
\[
 (u-C)\delta\rho-P_T\delta T=\rho U,\qquad
 (u-\beta)\delta T=\frac{uTP_T}{\rho^2c_v}\delta\rho .
\]
Its determinant is $(u-C)(u-\beta)-u(A-C)$, as required.
\end{proof}

In the static theory of a planar gas the change of the superfluid fraction at the transition can produce a jump in the sound speeds~\cite{OS}. At a fixed nonzero frequency the relevant pairs may have insufficient time to adjust. Following~\cite{WZZ}, we write $\rho_s(\omega)=\rho_s^0/\varepsilon(\omega)$ with $\rho_s^0$ the bare superfluid density. Set
\[
 r=\frac{\rho_s^0}{\rho},\qquad 0<r<1,\qquad
 B=\frac{T\bar s^2}{c_v}\frac{r}{1-r}.
\]
Then $\beta=B(1-r)/(\varepsilon-r)$. Our approximation to the dielectric function and the resulting coefficient are
\[
 \varepsilon(\omega)=1+\frac{\delta}{1-i\omega\tau},\qquad
 \beta(\omega)=\frac{B}{1+\alpha h(\omega)},\qquad
 h(\omega)=\frac{1}{1-i\omega\tau},\qquad \alpha=\frac{\delta}{1-r}.
\]
Here $\delta,\tau>0$. In particular $\beta(0)=B_0=B/(1+\alpha)$, whereas the high frequency limit is $B$. We discuss the replacement of the full dielectric function by this expression in Section 2.

There is a simple symmetric realization of the resulting response. Let $e_1,e_2$ be the canonical basis vectors and set
\[
 K=\begin{pmatrix}a&b\\ b&c\end{pmatrix}
 =k^2\begin{pmatrix} A&\sqrt{B(A-C)}\\ \sqrt{B(A-C)}&B\end{pmatrix},
 \qquad
 G(\omega)=\big[K-\omega^2 I-\alpha\omega^2h(\omega)e_2e_2^t\big]^{-1}.
\]
One has $\det K=k^4 BC>0$. Conversely every real positive definite matrix of this form with $b>0$ determines $A=a/k^2$, $B=c/k^2$ and $C=(a-b^2/c)/k^2$. The sign of $b$ can be fixed by orienting the second coordinate.

To make this normalization explicit, put $\varsigma=1$ for $P_T>0$ and $\varsigma=-1$ for $P_T<0$. Define $y$ in the linear equations by
\[
 \delta\bar s=-ik\bar s\,\varsigma\sqrt{\frac{r}{1-r}}\,y,\qquad
 \dot y=\varsigma\sqrt{\frac{1-r}{r}}\,(v_n-j/\rho).
\]
The second identity follows from entropy conservation. With $\delta\rho=-ik\rho x$ the pressure differential becomes $\delta P=-ik\rho(Ax+\sqrt{B(A-C)}\,y)$. The entropy equation for $u\delta\bar s$ then gives the second row of $G^{-1}$. In particular the velocity that enters the polarization law below is a scaled relative velocity.

\begin{prop}
The mass displacement under the acceleration $-ikU$ is $x=-ikG_{11}U$. In particular $-k^2\rho G_{11}$ is the density response of the preceding proposition with coefficient $\beta(\omega)$. The limiting squared sound speeds as $k\to0$ are
\[
 v_\pm^2=\frac{A+B_0\pm\sqrt{(A-B_0)^2+4B_0(A-C)}}2.
\]
They satisfy $0<v_-^2<C<A<v_+^2$.
\end{prop}

\begin{proof}
Inverting the matrix and dividing numerator and denominator by $1+\alpha h$ gives the stated identity, since $\delta\rho=-ik\rho x$. Substituting $\omega=kv$ into the dispersion relation, we obtain
\[
 v^4-(A+\beta(kv))v^2+C\beta(kv)=0.
\]
At $k=0$ the quadratic in $v^2$ is positive at zero and negative at $C$ and $A$. Its 2 positive roots are therefore simple and satisfy the stated inequalities. The analytic implicit function theorem continues both positive velocities to complex functions of $k$ near zero.
\end{proof}

For later use put $d_\pm=\Omega_\pm^2/k^2$, where $\Omega_\pm^2$ are the ordered eigenvalues of $K$. The same formula with $B$ in place of $B_0$ gives $d_\pm$. In the absence of the polarization the partial fractions are
\[
 -k^2G_{11}=\frac{w_-}{u-d_-}+\frac{w_+}{u-d_+},\qquad
 w_-=\frac{B-d_-}{d_+-d_-},\qquad w_+=\frac{d_+-B}{d_+-d_-}.
\]
Both weights are positive since $d_-<B<d_+$. Their sum is 1. Thus even a measurement involving only the mass has access to both modes. A small weight can make one of them difficult to see.

\section{How long does a vortex pair take to respond?}

We explain what information about the vortex pairs is retained by $\tau$. The dynamic theory of superfluid films goes back to Ambegaokar, Halperin, Nelson and Siggia~\cite{AHNS}. In the formulation of Wu, Zhang and Zhai~\cite{WZZ} there is a bound pair contribution and a separate term due to free vortices. We work below the transition and omit the latter. We truncate the pair separation to $d\leq l\leq R$, where $d$ is the core diameter. For this calculation we impose reflecting boundary conditions on the response function at both ends. The cutoff and boundary conditions are part of our approximation.

Let $\widetilde\varepsilon$ be the static dielectric function as a function of pair size. Put
\[
 \delta_R=\widetilde\varepsilon(R)-\widetilde\varepsilon(d)>0,\qquad
 M_R f=\frac{1}{\delta_R}\int_d^R f(l)\,d\widetilde\varepsilon(l).
\]
Here $d\widetilde\varepsilon$ is a positive measure. We use $D_v>0$ for the vortex diffusion constant. In the notation of Appendix B of~\cite{WZZ}, the radial equation for the response $g$ takes the form
\[
 (\mathcal L-i\omega)g=\mathcal L1,\qquad
 \mathcal L f=2D_v\left(-f''-\frac{3-\eta(l)}{l}f'
                            +\frac{\eta(l)}{l^2}f\right).
\]
We only require that $\eta$ be continuous and positive on the interval. The corresponding bound pair dielectric function is $1+\delta_R M_R g$. The zeroth order term $g(l,0)=1$ is fixed by the normalization.

\begin{thm}
With Neumann conditions at $d,R$, put $\nu=\min_{[d,R]}2D_v\eta(l)/l^2$. There is a unique time $\tau_R$ for which $1/(1-i\omega\tau_R)$ agrees with $M_R g$ to first order at zero. It satisfies
\[
 \tau_R=M_R\mathcal L^{-1}1,\qquad
 0<\tau_R\leq \nu^{-1},\qquad
 \left|M_Rg-\frac{1}{1-i\omega\tau_R}\right|\leq \frac{2\omega^2}{\nu^2}.
\]
The bound holds for every real frequency.
\end{thm}

\begin{proof}
Suppose $(\mathcal L-i\omega)f=w$. At a maximum of $|f|^2$ the real part of $\overline f f'$ vanishes and $Re(\overline f f'')\leq0$. These assertions hold also at the endpoints by the boundary conditions. Multiplying the equation by $\overline f$ and taking real parts gives
\[
 \nu\|f\|_\infty\leq \|w\|_\infty.
\]
The homogeneous equation has only the zero solution, so the regular boundary value problem has a unique solution for each continuous $w$, by variation of constants. The minimum principle applied to $\mathcal L f=1$ gives $f>0$.

Writing $R_\omega=(\mathcal L-i\omega)^{-1}$ we obtain
\[
 g=1+i\omega R_\omega1,\qquad
 R_\omega-R_0=i\omega R_\omega R_0 .
\]
Thus $M_Rg=1+i\omega M_RR_0 1$ up to an error bounded by $\omega^2/\nu^2$. The scalar fraction has the same expansion with remainder at most $\omega^2\tau_R^2$. The first derivatives determine $\tau_R$ uniquely.
\end{proof}

The estimate justifies a low frequency matching procedure for a fixed box. Its right hand side can already be large at $\omega\tau_R=1$. This matters here because the relative positions of $1/\tau_R$ and the sound frequencies will determine the direction in which a peak moves.

We next let $R$ grow. In the following calculation all restrictions of $\eta$ and $\widetilde\varepsilon$ come from fixed functions on the half-line. We write $f\asymp g$ when the quotient is bounded above and below by positive constants independent of $R$.

\begin{lem}
Assume $8/3<m_0\leq\eta(l)\leq M_0$. With the above boundary conditions the solution $f_R$ of $\mathcal L f_R=1$ satisfies
\[
 \frac{l^2}{4D_v(3M_0+12)}
 \leq f_R(l)\leq
 \frac{3l^2}{2D_v(3m_0-8)}.
\]
In particular $\tau_R\asymp M_R(l^2)$ uniformly in the cutoff.
\end{lem}

\begin{proof}
For any exponent $j$ the operator acts by
\[
 \mathcal L(l^j)=2D_v\big((j+1)\eta(l)-j(j+2)\big)l^{j-2}.
\]
Use the lower and upper comparison functions
\[
 f_-=\frac{l^2-l^4/(2R^2)}{2D_v(3M_0+12)},\qquad
 f_+=\frac{l^2+2d^3/l}{2D_v(3m_0-8)}.
\]
The displayed formula gives $\mathcal L f_-\leq1\leq\mathcal L f_+$. The outward derivatives of $f_-$ are at most zero and those of $f_+$ are at least zero. The minimum principle gives $f_-\leq f_R\leq f_+$. Bounding the correction terms on $[d,R]$ proves the assertion.
\end{proof}

For the static weight take the Kosterlitz-Thouless recursion in the normalization of~\cite{WZZ}. To avoid confusion with the matrix $K$ we denote the running stiffness by $J$. With $\xi=\log(l/d)$ and fugacity $Y$ the equations are
\[
 \frac{dJ^{-1}}{d\xi}=4\pi^3Y^2,\qquad
 \frac{dY}{d\xi}=(2-\pi J)Y,\qquad
 \widetilde\varepsilon(l)=\frac{J(0)}{J(\xi)}.
\]
The limiting stiffness $J_\infty$ on the superfluid side obeys $\pi J_\infty>2$. The endpoint $\pi J_\infty=2$ corresponds to the universal jump~\cite{NK}. The second moment of pair size has a different threshold.

\begin{thm}
Suppose $Y(0)>0$, $\pi J_\infty>2$ and $8/3<m_0\leq\eta\leq M_0$. For fixed $d,D_v$ the matched time has the following orders as $R\to\infty$,
\[
 \tau_R\asymp
 \begin{cases}
  1&\text{if }\pi J_\infty>3,\\
  \log(R/d)&\text{if }\pi J_\infty=3,\\
  (R/d)^{6-2\pi J_\infty}&\text{if }2<\pi J_\infty<3.
 \end{cases}
\]
In all $3$ cases the total dielectric increment has a finite positive limit.
\end{thm}

\begin{proof}
Put $q=\pi J_\infty-2>0$. Since $J$ decreases, $Y(\xi)\leq Y(0)e^{-q\xi}$. Integrating the first equation from $\xi$ to infinity now gives $J(\xi)-J_\infty=O(e^{-2q\xi})$. Consequently
\[
 e^{q\xi}Y(\xi)=Y(0)\exp\left(-\pi\int_0^\xi (J(v)-J_\infty)\,dv\right)
\]
has a strictly positive limit. In the variable $\xi$, the measure $d\widetilde\varepsilon$ is $4\pi^3J(0)Y(\xi)^2\,d\xi$. Its mass converges and its second moment in $l$ is comparable, for large $R$, to
\[
 d^2\int_0^{\log(R/d)}e^{(2-2q)\xi}\,d\xi .
\]
The lemma and the 3 possible signs of $2-2q$ give the result.
\end{proof}

Thus a finite static susceptibility does not ensure a finite relaxation time in the large box limit. The calculation concerns the slope at zero frequency. It leaves open the behavior of the full dielectric function when the frequency and inverse box size go to zero together.

There is a case where we can determine precisely what is lost by replacing all the response times by their mean. It occurs when the weight in the static recursion is also the weight for which the radial operator is symmetric. We now impose the relation
\[
 \eta(l)=2\pi J(\log(l/d)).
\]
To see the extra assumption here, Wu, Zhang and Zhai~\cite{WZZ} use
$\eta(l)=4T_c\widetilde\varepsilon(\infty,T_c)/(T\widetilde\varepsilon(l,T))$.
Inserting the universal jump gives $2\pi J(\xi)$ multiplied by
$T_cJ(0,T_c)/(TJ(0,T))$. Thus the relation holds if the bare superfluid density is taken to be independent of temperature over this comparison. For $\pi J_\infty>2$ this verifies the hypotheses on $\eta$ in Lemma 2.2 with $m_0=4$ and $M_0=2\pi J(0)$.

\begin{thm}
Assume the above relation, the static recursion with $Y(0)>0$, and the reflecting conditions on $[d,R]$. There is a positive random variable $\Theta$ with $0<\Theta\leq1/\nu$ such that
\[
 M_Rg=E\left(\frac1{1-i\omega\Theta}\right),\qquad
 E(\Theta)=\tau_R,\qquad E(\Theta^2)=M_R(f_R^2).
\]
Here $f_R=\mathcal L^{-1}1$. The error at every real frequency satisfies
\[
 \left|M_Rg-\frac1{1-i\omega\tau_R}\right|
 \leq\frac{\omega^2 Var(\Theta)}{1+\omega^2\tau_R^2}.
\]
The coefficient of $\omega^2$ in this bound is sharp at zero.
\end{thm}

\begin{proof}
The density of $M_R$ in $l$ is proportional to $w(l)=Y(\xi)^2/l$. The second recursion equation gives $w'/w=(3-\eta)/l$, whence
\[
 \mathcal L f=2D_v\left(-\frac{(wf')'}{w}+\frac{\eta}{l^2}f\right).
\]
With Neumann conditions this is a regular self-adjoint Sturm-Liouville operator in the space with scalar product $\langle u,v\rangle=M_R(u\overline v)$. Integration by parts gives
\[
 \langle\mathcal L f,f\rangle=
 2D_v M_R\left(|f'|^2+\frac{\eta}{l^2}|f|^2\right)\geq\nu\|f\|^2.
\]
Use the spectral measure of $\mathcal L^{-1}$ at the constant function $1$, which has norm $1$. It has no atom at zero by injectivity. Since $g=(I-i\omega\mathcal L^{-1})^{-1}1$, this measure gives the first identity. Applying the operator once and taking the squared norm gives the second moment. We also obtain
\[
 E(1/\Theta)=\langle\mathcal L1,1\rangle=2D_vM_R(\eta/l^2)<\infty .
\]

For the estimate subtract the value and the linear term of $h(u)=(1-i\omega u)^{-1}$ at $u=\tau_R$. The exact remainder gives
\[
 E(h(\Theta))-h(\tau_R)
 =-\frac{\omega^2}{(1-i\omega\tau_R)^2}
       E\left(\frac{(\Theta-\tau_R)^2}{1-i\omega\Theta}\right).
\]
Taking absolute values proves the inequality. After division by $\omega^2$ the modulus tends to $Var(\Theta)$ at zero.
\end{proof}

The distinction between the mean and the variance is important in a large box. The former fixes the slope of the response at zero frequency. The latter fixes the first error made by matching this slope.

\begin{cor}
Under the hypotheses of Theorem $2.3$ and the relation $\eta=2\pi J$, the mean stays bounded as $R\to\infty$ exactly when $\pi J_\infty>3$. The variance stays bounded exactly when $\pi J_\infty>4$. More precisely,
\[
 Var(\Theta)\asymp
 \begin{cases}
  \log(R/d)&\text{if }\pi J_\infty=4,\\
  (R/d)^{8-2\pi J_\infty}&\text{if }2<\pi J_\infty<4.
 \end{cases}
\]
In particular a bounded mean can coexist with a diverging variance.
\end{cor}

\begin{proof}
Lemma 2.2 gives $E(\Theta^2)\asymp M_R(l^4)$. In the proof of Theorem 2.3 replace the integral for the second moment of $l$ by
\[
 d^4\int_0^{\log(R/d)}e^{(4-2q)\xi}\,d\xi,\qquad q=\pi J_\infty-2 .
\]
This stays bounded precisely for $q>2$. When it diverges, $\tau_R^2$ is of smaller order by Theorem 2.3, including at $q=1,2$. Subtraction gives the result.
\end{proof}

These thresholds concern a Taylor expansion at zero. At a fixed positive frequency the complex average can still be well behaved when the variance diverges. We will compare the bound with a direct calculation in Section 8.

\section{Nonlinear polarization and periodic forcing}

Fix $k>0$ and let $K$ be a symmetric positive definite matrix with entries $a,b,c$ as in Section 1, with $b>0$. We first explain the choice of the nonlinear term. In time variables the factor $h$ in the linear response is realized by $\tau\dot p+p=\dot y$. A steady small relative velocity $v$ gives $p=v$. Suppose instead that the static polarization at small velocity has expansion $p=v+\gamma v^3+O(v^5)$, with $\gamma>0$. Inverting the series gives $v=p-\gamma p^3+O(p^5)$. Keeping just these 2 terms would lead to a decreasing inverse function at large $p$.

\begin{defn}
Our driven system for $q=(x,y)^t$ and $p$ is
\[
 \ddot q+Kq+\alpha\dot p\,e_2=F\cos(\omega t)e_1,\qquad
 \tau\dot p+\Phi'(p)=\dot y,\qquad
 \Phi(p)=\frac{p^2}{2}-\frac{\gamma p^4}{4}+\frac{\gamma^2p^6}{6}.
\]
Here $\tau,\alpha,\gamma,\omega>0$. The force parameter $F$ is a signed modal acceleration. The coefficient $\gamma$ has the units of an inverse speed squared.
\end{defn}

The symmetry under simultaneous reversal of the forcing and of all the unknowns rules out a quadratic term. Our choice of the sign of the cubic term is an assumption. In helium films Yu~\cite{Yu} studied the response at finite frequency. Gillis, Volz and Mochel~\cite{GVM} included the flow velocity in the dissipation from both free vortices and bound pairs. Here we ask what the bound pair channel alone can produce. The term of degree 5 is convenient because
\[
 \Phi''(p)=5(\gamma p^2-3/10)^2+11/20.
\]
In particular the static polarization is single valued. In the linearization, $\dot p$ has amplitude $-\omega^2h(\omega)y$ when $y$ denotes the complex displacement amplitude. This gives exactly the matrix $G$ of Section 1.

\begin{prop}
Every solution exists for all positive times. Its energy obeys
\[
 E=\frac{|\dot q|^2+q^tKq}{2}+\alpha\Phi(p),\qquad
 \dot E=F\dot x\cos(\omega t)-\alpha\tau\dot p^2.
\]
At zero forcing every solution converges to rest and the linearization at rest has all eigenvalues in the open left half-plane.
\end{prop}

\begin{proof}
Take the scalar product of the mechanical equation with $\dot q$ and use $\dot y=\tau\dot p+\Phi'(p)$. This gives the identity. The energy controls the squared norm of the state and $\dot E\leq |F|\sqrt{2E}$, so no finite forward time blowup is possible.

For $F=0$ every orbit is bounded. On a bounded complete orbit in $\{\dot p=0\}$, $\dot y$ is constant, hence zero. Strict convexity gives $p=0$. Now $bx+cy=0$ forces $x$ to be constant as well, so $Kq=0$. The only such orbit is the origin. The limit set of any forward orbit is invariant and the energy is constant there, giving convergence. The same proof applies to the linearized equations with $\Phi(p)=p^2/2$. Convergence of all solutions of this finite dimensional linear system gives the spectral assertion.
\end{proof}

For a $2\pi/\omega$-periodic function $f$ we use the mean and first complex amplitude
\[
 \langle f\rangle=\frac{\omega}{2\pi}\int_0^{2\pi/\omega} f(t)\,dt,\qquad
 \widehat f=2\langle f(t)e^{i\omega t}\rangle.
\]
Thus $Re(\widehat f e^{-i\omega t})$ is the first harmonic of a real function $f$. In particular $Im(\widehat f)$ is the coefficient of $\sin\omega t$.

\begin{thm}
On every compact frequency interval in $(0,\infty)$ and for sufficiently small $|F|$ there is a locally unique periodic solution near zero. It is attracting and depends real analytically on $F,\omega$ in the phase variable $\omega t$. The normalized absorption
\[
 \mathcal A_F(\omega)=Im(\widehat x/F),\qquad
 \frac{F^2\omega}{2}\mathcal A_F(\omega)=\alpha\tau\langle\dot p^2\rangle
\]
extends analytically in $F^2$ through zero. It is strictly positive for small nonzero $F$.
\end{thm}

\begin{proof}
Advance the 5 state variables by one period. At $F=0$ the derivative of this map at zero is the exponential of the linear generator times the period. Its eigenvalues have modulus strictly less than 1. The analytic implicit function theorem applied to the fixed point equation gives the solution and continuity of the derivative gives attraction. Local uniqueness and compactness give a uniform neighborhood for the stated interval. Reversing $F$ reverses the solution, proving the assertion about $F^2$.

Average the energy identity over a period and integrate by parts in the forcing term. If the average loss vanished, $\dot p$ would vanish identically, forcing both displacements to be constant as in the previous proof. This is impossible for a nonzero sinusoidal force.
\end{proof}

There is a distinction between the energy absorbed per cycle and the power absorbed per unit time. At fixed $F$ the former is $\pi F^2\mathcal A_F$, while the latter is proportional to $\omega\mathcal A_F$. Multiplication by $\omega$ can move a maximum. We always use the first quantity divided by $\pi F^2$.

\medskip
\noindent{\em The linear response.}
We finish by computing the absorption in the limit of weak forcing. Let $s=\omega^2$. From now on we use $P$ for a polynomial, with the thermodynamic pressure absorbed into the constants. Put
\[
 P(s)=(a-s)(c-s)-b^2,\qquad
 Q(s)=P(s)-\alpha s(a-s),\qquad
 D(s)=Q(s)^2+\tau^2sP(s)^2.
\]
The polynomials $P,Q$ have no common positive root. Indeed such a root would have to be $a$, whereas $P(a)=-b^2$. The expressions needed for the linear response are
\[
 G_{11}=\frac{(c-s)(1-i\omega\tau)-\alpha s}
                   {Q(s)-i\omega\tau P(s)},\qquad
 hG_{12}=\frac{-b}{Q(s)-i\omega\tau P(s)} .
\]
In particular the imaginary part of the first fraction is
\[
 \mathcal A_0(\omega)=\frac{\alpha\tau b^2s^{3/2}}{D(s)} .
\]
At either end of the positive half-line this function tends to zero. The orders of vanishing make it possible to use both positive and negative spectral moments.

\section{Spectral moments and relaxation times}

How much can we learn about the gas from the shape of the linear spectrum? We first ask which properties of the spectrum are independent of the distribution of response times. In the matrix $G$ of Section 1 replace $h(\omega)$ by
\[
 h(\omega)=E\left(\frac1{1-i\omega\Theta}\right),\qquad
 \Theta>0,\quad E(\Theta)+E(1/\Theta)<\infty .
\]
This includes the finite interval response of Theorem 2.4 and the case $\Theta=\tau$ of Section 3. In both cases $\mathcal A_0=Im(G_{11})$. The next 2 results apply before choosing a single time.

\begin{thm}
For the above mixture the density
\[
 f(x)=\frac{k^2}{\pi}\mathcal A_0(k\sqrt x),\qquad x>0,
\]
is a probability density. Its Stieltjes transform for $t>0$ is
\[
 \int_0^\infty\frac{f(x)}{t+x}\,dx
   =\frac{t+\beta_t}{t^2+(A+\beta_t)t+C\beta_t},\qquad
 \beta_t=\frac{B}{1+\alpha h(ik\sqrt t)}.
\]
A real moment of order $p$ is finite precisely when $-5/2<p<5/2$.
\end{thm}

\begin{proof}
We first exclude poles, since the finite dimensional stability argument no longer applies directly. For $z=-i\omega$ with $Re(z)>0$ the matrix
\[
 \frac{G(iz)^{-1}}{z}=\frac Kz+z I+
          \alpha E\left(\frac{z}{1+z\Theta}\right)e_2e_2^t
\]
has strictly positive Hermitian part. Indeed the last scalar has positive real part since
$Re(z/(1+z\Theta))=(Re(z)+|z|^2\Theta)/|1+z\Theta|^2$.
For purely imaginary $z\ne0$ this last real part is still strictly positive. A null vector would have second coordinate zero and then first coordinate zero since $b>0$. At zero use invertibility of $K$.

On the plane cut along the negative real axis put $\mathcal G(t)=k^2G_{11}(ik\sqrt t)$ with the principal square root. The preceding argument and the integral formula for $h$ give holomorphy. Direct substitution gives the fraction in the statement. In the closed right half-plane $|h(iz)|\leq1$ and $|zh(iz)|\leq E(1/\Theta)$. Thus $\mathcal G$ is bounded near zero and $\mathcal G(t)=1/t+O(1/t^2)$ at infinity, uniformly up to the cut.

At $-x$ the upper and lower boundary values correspond to frequencies $-k\sqrt x$ and $k\sqrt x$. They are conjugates and the latter has imaginary part $\pi f(x)$. Cauchy's formula around the cut gives the integral in the statement, since both circular arcs disappear in the limit.

At positive real $\omega$ direct inversion gives, with $s=\omega^2$,
\[
 \mathcal A_0(\omega)=
 \frac{\alpha s b^2 Im(h(\omega))}
 {|P(s)-\alpha s(a-s)h(\omega)|^2}>0 .
\]
We have $Im(h(\omega))/\omega\to E(\Theta)$ at zero and $\omega Im(h(\omega))\to E(1/\Theta)$ at infinity, by dominated convergence. Thus
\[
 \begin{aligned}
 f(x)&\sim\frac{\alpha b^2 k^5 E(\Theta)}{\pi(ac-b^2)^2}x^{3/2}
        &&(x\downarrow0),\\
 f(x)&\sim\frac{\alpha b^2 E(1/\Theta)}{\pi k^5}x^{-7/2}
        &&(x\to\infty).
 \end{aligned}
\]
These equivalents give the precise moment interval. Monotone convergence applied to $t\mathcal G(t)$ gives the total mass $1$.
\end{proof}

After the substitution $x=\omega^2/k^2$ the mass identity becomes
\[
 \frac{2}{\pi}\int_0^\infty \omega\mathcal A_0(\omega)\,d\omega=1 .
\]
The factor $\omega$ in the measure is important. Taking moments directly against the graph of the absorption would give different formulas.

\begin{thm}
For $X$ with the above density, the first moments and variances are
\[
 \begin{aligned}
 E(X)&=A,& Var(X)&=(A-C)B,\\
 E(1/X)&=1/C,& Var(1/X)&=\frac{A-C}{C^2B_0}.
 \end{aligned}
\]
In particular $Corr(X,1/X)=-1/\sqrt{1+\alpha}$, independently of $k$ and the distribution of $\Theta$.
\end{thm}

\begin{proof}
Expansion at infinity gives
\[
 \mathcal G(t)=\frac1t-\frac{A}{t^2}
       +\frac{A^2+(A-C)B}{t^3}+O(t^{-7/2}).
\]
For the integral representation the first 3 coefficients are $1,-E(X),E(X^2)$ by the finite second moment and dominated convergence. At the other end use
\[
 \mathcal G(t)-\frac1C=
 -\frac{t(t+A-C+\beta_t)}{C(t^2+(A+\beta_t)t+C\beta_t)}.
\]
This gives the value $1/C$ and right derivative $-(A-C+B_0)/(C^2B_0)$ at zero. They are $E(1/X)$ and $-E(1/X^2)$ respectively. Finally $Cov(X,1/X)=1-A/C$, so the correlation is $-\sqrt{B_0/B}$.
\end{proof}

The covariance is determined by the thermodynamic derivatives alone. The extra information in the correlation comes from the fact that the ordinary variance involves the unrelaxed coefficient and the inverse variance involves the relaxed one.

\begin{cor}
In the single time model suppose $k$ and the entire normalized linear spectrum are known. With $V=Var(X)$, $W=Var(1/X)$ and $C_\infty=\lim_{x\to\infty}x^{7/2}f(x)$ we have
\[
 B=\frac{V}{A-C},\qquad
 \alpha=\frac{C^2VW}{(A-C)^2}-1,\qquad
 \tau=\frac{\alpha V}{\pi k C_\infty}.
\]
Thus all the coefficients of the linear system are determined, with the orientation $b>0$ fixed as above.
\end{cor}

\begin{proof}
The means give $A,C$. The 2 variances give $B,B_0$ and hence $\alpha$. In the high frequency equivalent substitute $b^2=k^4B(A-C)=k^4V$. This gives the last identity and the matrix follows from Section 1.
\end{proof}

The same transform also tests the choice of a single time. Once $A,B,C,\alpha$ are known from the moments, put $u=k\sqrt t$ and $g=\mathcal G(t)$. Solving the fraction for its unknown coefficient gives
\[
 \beta_t=\frac{t-g(t^2+At)}{g(t+C)-1},\qquad
 h(iu)=\frac{B-\beta_t}{\alpha\beta_t}.
\]
The first denominator is strictly negative since $(t+C)(t+\beta_t)-(t^2+(A+\beta_t)t+C\beta_t)=-(A-C)t$. The function $h(iu)$ determines the distribution of $\Theta$ by uniqueness of the Stieltjes transform, since $h(iu)/u=E((1/u+\Theta)^{-1})$.

\begin{prop}
For a mixture as in Theorem $4.1$ define the time inferred at $u>0$ by
\[
 \tau_{\rm eff}(u)=\frac{1/h(iu)-1}{u}.
\]
This time decreases from $E(\Theta)$ to $1/E(1/\Theta)$. Equality of its values at any $2$ distinct positive arguments characterizes a single relaxation time.
\end{prop}

\begin{proof}
Set $W=(1+u\Theta)^{-1}$, so $h(iu)=E(W)$. Then
\[
 \tau_{\rm eff}(u)=\frac{E(\Theta W)}{E(W)},\qquad
 \tau_{\rm eff}'(u)=-\frac{Var(W)}{u^2 E(W)^2}.
\]
The derivative follows from $u\,\partial_u W=W^2-W$. It is strictly negative unless $\Theta$ is constant. The limits follow by dominated convergence at zero and by $uE(W)\to E(1/\Theta)$ at infinity.
\end{proof}

The argument $u$ here is on the imaginary frequency axis. Each transform value uses the real spectrum over the entire half-line. The test therefore requires more information than 2 measurements of absorption.

For a finite measurement window $x_{\min}<x<x_{\max}$ the tails of the second moments decay slowly. The loss of $E(X^2)$ at the upper end is asymptotic to $2C_\infty/\sqrt{x_{\max}}$. With $C_0=\lim_{x\downarrow0}x^{-3/2}f(x)$ the loss of $E(1/X^2)$ at the lower end is asymptotic to $2C_0\sqrt{x_{\min}}$. These estimates follow by integration. A physical use of the reconstruction would require information about the missing spectral weight and about the frequency range of hydrodynamics.

\section{Counting peaks from 6 measurements}

Can we detect a second peak even if none of our measurements is near it? We return to the single time model for the rest of the paper. For exact data the same polynomial that allows us to reconstruct the spectrum also gives the number of peaks.

Suppose the detector has an unknown gain $g>0$ which is constant over the frequencies used. Its output is $Y(\omega)=g\mathcal A_0(\omega)$. How many values of $Y$ determine the linear system?

\begin{thm}
The values of $Y$ at any $6$ distinct positive frequencies determine $a,b,c,\alpha,\tau$ and $g$ uniquely. At any $5$ distinct positive frequencies and for every admissible system there is a continuous family of distinct nearby systems with the same readings, allowing the gain to vary.
\end{thm}

\begin{proof}
The measured quantities $\omega^3/Y(\omega)$ are values at $s=\omega^2$ of the polynomial $D(s)/(g\alpha\tau b^2)$ of degree 5. Interpolation gives this polynomial. Dividing by its leading coefficient gives the monic polynomial $D_m=D/\tau^2$.

Consider the characteristic polynomial in the time exponent $z$ of the linear system. With $S_K=a+c$ and $\Delta_K=ac-b^2$ it is
\[
 \mathcal P(z)=\frac{Q(-z^2)+\tau zP(-z^2)}{\tau}
 =z^5+\frac{1+\alpha}{\tau}z^4+S_K z^3+
             \frac{S_K+\alpha a}{\tau}z^2+\Delta_K z+\frac{\Delta_K}\tau .
\]
Indeed the determinant in the 3 amplitudes $x,y,p$ is $(1+\tau z)P(-z^2)+\alpha z^2(a+z^2)$. Section 3 gives all roots of $\mathcal P$ in the open left half-plane. The spectral factorization
\[
 D_m(-z^2)=\mathcal P(z)\mathcal P(-z)
\]
therefore determines $\mathcal P$ uniquely by taking the 5 roots in that half-plane with multiplicity and leading coefficient 1.

Writing $\mathcal P=z^5+r_4z^4+r_3z^3+r_2z^2+r_1z+r_0$ gives successively
\[
 \tau=\frac{r_1}{r_0},\quad
 \alpha=\tau r_4-1,\quad a=\frac{\tau r_2-r_3}{\alpha},\quad
 c=r_3-a,\quad b=\sqrt{ac-r_1}.
\]
The leading coefficient of the interpolating polynomial is $\tau/(g\alpha b^2)$, so $g$ is determined as well.

For 5 readings at squared frequencies $s_i$, perturb the interpolating polynomial of the original system by $\varepsilon\prod_{i=1}^5(s-s_i)$. Its leading coefficient stays positive for small $|\varepsilon|$. Normalize as above. The roots of the even polynomial stay off the imaginary axis. The monic left half-plane factor is real and depends continuously on the coefficients, including in the case of multiple roots, by continuity of the unordered roots. All strict inequalities in the reconstruction persist. The formulas thus produce admissible parameters giving exactly the perturbed polynomial. This family changes the monic polynomial for $\varepsilon\ne0$, since the original polynomial is positive at the sample points. Hence the change cannot be absorbed by the gain alone.
\end{proof}

The proof uses the polynomial structure over the entire frequency axis even though it only requires 6 measurements. An additional reading provides a consistency check. Interpolation of noisy data can be quite unstable, especially when the frequencies are close together.

Consider the example of separated resonances in Section 9 with $\alpha=0.1$ and $\tau=1$. Take $g=7$ and the 2 sets of frequencies
\[
 \begin{aligned}
 I&=\{0.50,0.78,0.95,1.26,1.49,1.72\},\\
 II&=\{0.65,0.70,0.75,0.80,0.85,0.90\}.
 \end{aligned}
\]
Multiply each reading by $1\pm\varepsilon$, independently, and apply the reconstruction to all 64 choices. We count those for which the leading coefficient is positive, the stable factor exists and the recovered parameters are admissible. For these choices we give the largest relative error in any of the 5 system parameters.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|}
\hline
&\multicolumn{2}{c|}{Set $I$}&\multicolumn{2}{c|}{Set $II$}\\
\hline
$\varepsilon$ & Count & Largest error & Count & Largest error\\
\hline
$10^{-6}$ & $64$ & $0.00000784$ & $53$ & $0.356$\\
$10^{-5}$ & $64$ & $0.00007841$ & $35$ & $1.716$\\
$10^{-4}$ & $64$ & $0.00078508$ & $33$ & $5.916$\\
$10^{-3}$ & $64$ & $0.00794747$ & $33$ & $11.632$\\
\hline
\end{tabular}
\end{center}

The first set samples both resonances. The second concentrates on the lower one. Exact identifiability gives little protection against such a restriction of the frequency window.

\medskip
\noindent{\em Counting the maxima.}
For the peak count we need only the polynomial recovered by interpolation, up to a constant factor. The 2 conservative frequencies alone do not tell us how many maxima will be visible, since the damping itself depends on frequency.

Write $\mathcal B_0(s)=\mathcal A_0(\sqrt s)$ and use a prime for differentiation in $s$. We have
\[
 \mathcal B_0'(s)=\frac{\alpha\tau b^2\sqrt s}{2D(s)^2}H(s),
 \qquad H(s)=3D(s)-2sD'(s).
\]
The constant term of $H$ is $3(ac-b^2)^2$ and the leading term is $-7\tau^2s^5$. Thus the number of positive roots, counted with multiplicity, is odd.

\begin{thm}
For $a,b,c,\alpha,\tau>0$ with $ac>b^2$, the polynomial $H$ has at most $3$ positive roots, counted with multiplicity. The absorption has either $1$ or $2$ local maxima. If it has $2$, both are simple and they are separated by a simple local minimum.
\end{thm}

\begin{proof}
Divide $K$ and $s$ by $a+c$ and use the new variable, still denoted by $s$. After dropping a common positive factor we have
\[
 P=s^2-s+w,\qquad Q=\sigma s^2-\Lambda s+w,\qquad D=Q^2+T_K sP^2,
\]
where
\[
 w=\frac{ac-b^2}{(a+c)^2},\qquad \sigma=1+\alpha,\qquad
 \Lambda=1+\frac{\alpha a}{a+c},\qquad T_K=\tau^2(a+c).
\]
This change preserves positive roots and their multiplicities. Suppose all 5 roots $s_1,\ldots,s_5$ are positive. Denote by $e_j$ their elementary symmetric functions and put $S=\sum_i1/s_i$. Comparing coefficients of $H$ gives
\[
 \begin{aligned}
 e_1&=\frac57(2-\sigma^2/T_K),&
 e_2&=\frac37(1+2w-2\sigma\Lambda/T_K),\\
 e_3&=\frac17(2w-(\Lambda^2+2\sigma w)/T_K),&
 S&=\frac{2\Lambda-T_K w}{3w}.
 \end{aligned}
\]
Put $x=T_K w$. Positivity of $e_3,S$ implies $\Lambda^2/2<x<2\Lambda$, in particular $1<\Lambda<4$. In the expansion of $e_3S$ every pair occurs 3 times on canceling a factor of a triple. All other terms are positive. It follows that
\[
 e_2\leq\frac{e_3S}{3}
 \leq\frac{(2-\Lambda^2/x)(2\Lambda-x)}{63}
 \leq\frac{(2\sqrt\Lambda-\Lambda)^2}{63}\leq\frac1{63}.
\]
For the penultimate inequality expand the product and use $2x+2\Lambda^3/x\geq4\Lambda^{3/2}$.

On the other hand Cauchy's inequality gives $e_1 S\geq25$. Using $S\leq2\Lambda/(3w)$ yields
\[
 \frac{\sigma^2}{T_K}\leq 2-\frac{105w}{2\Lambda},\qquad
 \left(\frac{\sigma\Lambda}{T_K}\right)^2
 \leq \left(2-\frac{105w}{2\Lambda}\right)2w
 \leq\frac{4\Lambda}{105}<\frac{16}{105}.
\]
Here $\Lambda^2/T_K<2w$ gives the middle estimate and the quadratic in $w$ has been maximized. Consequently
\[
 e_2>\frac37\left(1-\frac8{\sqrt{105}}\right)>\frac1{63},
\]
a contradiction. The signs at zero and infinity now give the assertions about maxima.
\end{proof}

One can therefore count the peaks by the positive roots of $H$ without resolving small differences in heights. Here 3 distinct positive roots give 2 peaks. A double root and a simple root give 1 peak and a stationary inflection. Section 7 gives an exact instance of this last configuration. The following figure illustrates the distinction between 2 frequencies and 2 maxima.

\begin{center}\begin{minipage}{0.96\linewidth}
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {Two simple maxima};
\draw[black!14] (0.0000,0.0000) -- (5.6400,0.0000);
\node[left] at (0.0000,0.0000) {$ 0 $};
\draw[black!14] (0.0000,0.9941) -- (5.6400,0.9941);
\node[left] at (0.0000,0.9941) {$ 10 $};
\draw[black!14] (0.0000,1.9882) -- (5.6400,1.9882);
\node[left] at (0.0000,1.9882) {$ 20 $};
\draw[black!14] (0.0000,2.9824) -- (5.6400,2.9824);
\node[left] at (0.0000,2.9824) {$ 30 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ 0.4 $};
\draw[black!60] (1.2086,0.0000) -- ++(0,-.08) node[below,black] {$ 0.7 $};
\draw[black!60] (2.4171,0.0000) -- ++(0,-.08) node[below,black] {$ 1 $};
\draw[black!60] (3.6257,0.0000) -- ++(0,-.08) node[below,black] {$ 1.3 $};
\draw[black!60] (4.8343,0.0000) -- ++(0,-.08) node[below,black] {$ 1.6 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$\omega$};
\draw[black!40,dashed] (1.5625,0.0000) -- (1.5625,3.1422);
\draw[black!40,dashed] (4.3812,0.0000) -- (4.3812,1.0612);
\draw[line width=1.05pt,blue!80!black] plot coordinates {
(0.0000,0.0004)(0.0474,0.0004)(0.0948,0.0005)(0.1422,0.0005)(0.1896,0.0006)
(0.2370,0.0007)(0.2844,0.0008)(0.3318,0.0009)(0.3792,0.0011)(0.4266,0.0012)
(0.4739,0.0014)(0.5213,0.0016)(0.5687,0.0018)(0.6161,0.0021)(0.6635,0.0025)
(0.7109,0.0029)(0.7583,0.0034)(0.8057,0.0041)(0.8531,0.0049)(0.9005,0.0059)
(0.9479,0.0071)(0.9953,0.0087)(1.0427,0.0109)(1.0901,0.0137)(1.1375,0.0177)
(1.1849,0.0234)(1.2323,0.0318)(1.2797,0.0451)(1.3271,0.0675)(1.3731,0.1073)
(1.3745,0.1089)(1.3801,0.1161)(1.3871,0.1260)(1.3941,0.1371)(1.4012,0.1496)
(1.4082,0.1637)(1.4152,0.1798)(1.4218,0.1973)(1.4222,0.1983)(1.4292,0.2195)
(1.4362,0.2440)(1.4432,0.2726)(1.4502,0.3061)(1.4573,0.3455)(1.4643,0.3925)
(1.4692,0.4312)(1.4713,0.4487)(1.4783,0.5165)(1.4853,0.5991)(1.4923,0.7004)
(1.4993,0.8256)(1.5064,0.9809)(1.5134,1.1741)(1.5166,1.2794)(1.5204,1.4129)
(1.5274,1.7034)(1.5344,2.0441)(1.5414,2.4165)(1.5484,2.7742)(1.5554,3.0419)
(1.5625,3.1422)(1.5640,3.1369)(1.5695,3.0431)(1.5765,2.7823)(1.5835,2.4373)
(1.5905,2.0796)(1.5975,1.7521)(1.6045,1.4716)(1.6114,1.2426)(1.6115,1.2393)
(1.6186,1.0498)(1.6256,0.8960)(1.6326,0.7710)(1.6396,0.6689)(1.6466,0.5848)
(1.6536,0.5151)(1.6588,0.4709)(1.6606,0.4568)(1.6676,0.4078)(1.6747,0.3661)
(1.6817,0.3306)(1.6887,0.3000)(1.6957,0.2734)(1.7027,0.2503)(1.7062,0.2399)
(1.7097,0.2301)(1.7167,0.2123)(1.7237,0.1965)(1.7308,0.1825)(1.7378,0.1699)
(1.7448,0.1587)(1.7518,0.1486)(1.7536,0.1462)(1.8010,0.0995)(1.8484,0.0729)
(1.8958,0.0563)(1.9432,0.0453)(1.9906,0.0375)(2.0380,0.0318)(2.0854,0.0276)
(2.1328,0.0243)(2.1802,0.0217)(2.2276,0.0196)(2.2750,0.0179)(2.3224,0.0165)
(2.3697,0.0154)(2.4171,0.0144)(2.4645,0.0136)(2.5119,0.0129)(2.5593,0.0124)
(2.6067,0.0119)(2.6541,0.0115)(2.7015,0.0111)(2.7489,0.0109)(2.7963,0.0107)
(2.8437,0.0105)(2.8911,0.0104)(2.9385,0.0103)(2.9859,0.0103)(3.0333,0.0103)
(3.0807,0.0104)(3.1281,0.0105)(3.1755,0.0106)(3.2229,0.0109)(3.2703,0.0111)
(3.3176,0.0115)(3.3650,0.0119)(3.4124,0.0123)(3.4598,0.0129)(3.5072,0.0136)
(3.5546,0.0145)(3.6020,0.0155)(3.6494,0.0167)(3.6968,0.0181)(3.7442,0.0199)
(3.7916,0.0221)(3.8390,0.0249)(3.8864,0.0285)(3.9338,0.0332)(3.9812,0.0395)
(4.0286,0.0482)(4.0760,0.0609)(4.1234,0.0802)(4.1708,0.1118)(4.1919,0.1327)
(4.1989,0.1410)(4.2059,0.1501)(4.2129,0.1601)(4.2182,0.1682)(4.2199,0.1711)
(4.2269,0.1834)(4.2339,0.1969)(4.2410,0.2121)(4.2480,0.2289)(4.2550,0.2478)
(4.2620,0.2690)(4.2655,0.2807)(4.2690,0.2928)(4.2760,0.3196)(4.2830,0.3499)
(4.2900,0.3840)(4.2971,0.4225)(4.3041,0.4659)(4.3111,0.5147)(4.3129,0.5285)
(4.3181,0.5689)(4.3251,0.6288)(4.3321,0.6938)(4.3391,0.7627)(4.3461,0.8334)
(4.3532,0.9024)(4.3602,0.9651)(4.3603,0.9665)(4.3672,1.0160)(4.3742,1.0494)
(4.3812,1.0612)(4.3882,1.0493)(4.3952,1.0150)(4.4022,0.9621)(4.4077,0.9113)
(4.4093,0.8961)(4.4163,0.8230)(4.4233,0.7477)(4.4303,0.6743)(4.4373,0.6051)
(4.4443,0.5416)(4.4513,0.4843)(4.4551,0.4559)(4.4583,0.4333)(4.4654,0.3881)
(4.4724,0.3483)(4.4794,0.3133)(4.4864,0.2825)(4.4934,0.2555)(4.5004,0.2317)
(4.5025,0.2252)(4.5074,0.2108)(4.5144,0.1922)(4.5215,0.1758)(4.5285,0.1612)
(4.5355,0.1482)(4.5425,0.1365)(4.5495,0.1261)(4.5499,0.1255)(4.5565,0.1167)
(4.5635,0.1083)(4.5705,0.1007)(4.5973,0.0775)(4.6447,0.0516)(4.6921,0.0363)
(4.7395,0.0266)(4.7869,0.0202)(4.8343,0.0157)(4.8817,0.0125)(4.9291,0.0101)
(4.9765,0.0083)(5.0239,0.0069)(5.0713,0.0058)(5.1187,0.0049)(5.1661,0.0042)
(5.2134,0.0036)(5.2608,0.0031)(5.3082,0.0027)(5.3556,0.0024)(5.4030,0.0021)
(5.4504,0.0019)(5.4978,0.0017)(5.5452,0.0015)(5.5926,0.0013)(5.6400,0.0012)
};
\fill[brown!90!black] (1.5625,3.1422) circle (1.7pt);
\fill[brown!90!black] (4.3812,1.0612) circle (1.7pt);
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {A stationary inflection};
\draw[black!14] (0.0000,0.0000) -- (5.6400,0.0000);
\node[left] at (0.0000,0.0000) {$ 0 $};
\draw[black!14] (0.0000,0.7042) -- (5.6400,0.7042);
\node[left] at (0.0000,0.7042) {$ 1 $};
\draw[black!14] (0.0000,1.4083) -- (5.6400,1.4083);
\node[left] at (0.0000,1.4083) {$ 2 $};
\draw[black!14] (0.0000,2.1125) -- (5.6400,2.1125);
\node[left] at (0.0000,2.1125) {$ 3 $};
\draw[black!14] (0.0000,2.8167) -- (5.6400,2.8167);
\node[left] at (0.0000,2.8167) {$ 4 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ 0.4 $};
\draw[black!60] (1.2086,0.0000) -- ++(0,-.08) node[below,black] {$ 0.7 $};
\draw[black!60] (2.4171,0.0000) -- ++(0,-.08) node[below,black] {$ 1 $};
\draw[black!60] (3.6257,0.0000) -- ++(0,-.08) node[below,black] {$ 1.3 $};
\draw[black!60] (4.8343,0.0000) -- ++(0,-.08) node[below,black] {$ 1.6 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$\omega$};
\draw[black!40,dashed] (1.3764,0.0000) -- (1.3764,3.0746);
\draw[black!40,dashed] (2.4171,0.0000) -- (2.4171,1.6399);
\draw[line width=1.05pt,magenta!85!black] plot coordinates {
(0.0000,0.0313)(0.0474,0.0365)(0.0948,0.0425)(0.1422,0.0496)(0.1896,0.0579)
(0.2370,0.0677)(0.2844,0.0793)(0.3318,0.0931)(0.3792,0.1096)(0.4266,0.1293)
(0.4739,0.1530)(0.5213,0.1816)(0.5687,0.2163)(0.6161,0.2586)(0.6635,0.3104)
(0.7109,0.3740)(0.7583,0.4524)(0.8057,0.5491)(0.8531,0.6686)(0.9005,0.8156)
(0.9479,0.9953)(0.9953,1.2118)(1.0427,1.4669)(1.0901,1.7569)(1.1375,2.0701)
(1.1849,2.3842)(1.1871,2.3983)(1.1941,2.4428)(1.2011,2.4865)(1.2081,2.5294)
(1.2151,2.5712)(1.2221,2.6118)(1.2291,2.6513)(1.2323,2.6685)(1.2362,2.6894)
(1.2432,2.7261)(1.2502,2.7613)(1.2572,2.7949)(1.2642,2.8268)(1.2712,2.8569)
(1.2782,2.8852)(1.2797,2.8907)(1.2852,2.9116)(1.2923,2.9361)(1.2993,2.9587)
(1.3063,2.9792)(1.3133,2.9977)(1.3203,3.0142)(1.3271,3.0281)(1.3273,3.0286)
(1.3343,3.0411)(1.3413,3.0515)(1.3484,3.0599)(1.3554,3.0664)(1.3624,3.0710)
(1.3694,3.0737)(1.3745,3.0745)(1.3764,3.0746)(1.3834,3.0737)(1.3904,3.0711)
(1.3974,3.0669)(1.4045,3.0612)(1.4115,3.0540)(1.4185,3.0453)(1.4218,3.0407)
(1.4255,3.0354)(1.4325,3.0241)(1.4395,3.0117)(1.4465,2.9982)(1.4536,2.9837)
(1.4606,2.9683)(1.4676,2.9519)(1.4692,2.9479)(1.4746,2.9348)(1.4816,2.9170)
(1.4886,2.8985)(1.4956,2.8794)(1.5026,2.8598)(1.5097,2.8398)(1.5166,2.8194)
(1.5167,2.8193)(1.5237,2.7986)(1.5307,2.7775)(1.5377,2.7562)(1.5447,2.7347)
(1.5517,2.7131)(1.5587,2.6913)(1.5640,2.6749)(1.5658,2.6696)(1.6114,2.5286)
(1.6588,2.3892)(1.7062,2.2617)(1.7536,2.1481)(1.8010,2.0488)(1.8484,1.9635)
(1.8958,1.8910)(1.9432,1.8304)(1.9906,1.7804)(2.0380,1.7400)(2.0854,1.7081)
(2.1328,1.6837)(2.1802,1.6658)(2.2276,1.6534)(2.2278,1.6534)(2.2348,1.6520)
(2.2418,1.6507)(2.2488,1.6495)(2.2559,1.6484)(2.2629,1.6473)(2.2699,1.6464)
(2.2750,1.6458)(2.2769,1.6455)(2.2839,1.6447)(2.2909,1.6440)(2.2979,1.6434)
(2.3049,1.6428)(2.3120,1.6423)(2.3190,1.6419)(2.3224,1.6417)(2.3260,1.6415)
(2.3330,1.6412)(2.3400,1.6409)(2.3470,1.6406)(2.3540,1.6404)(2.3610,1.6403)
(2.3681,1.6402)(2.3697,1.6401)(2.3751,1.6401)(2.3821,1.6400)(2.3891,1.6399)
(2.3961,1.6399)(2.4031,1.6399)(2.4101,1.6399)(2.4171,1.6399)(2.4242,1.6399)
(2.4312,1.6399)(2.4382,1.6399)(2.4452,1.6399)(2.4522,1.6398)(2.4592,1.6397)
(2.4645,1.6397)(2.4662,1.6396)(2.4732,1.6395)(2.4803,1.6393)(2.4873,1.6391)
(2.4943,1.6389)(2.5013,1.6385)(2.5083,1.6382)(2.5119,1.6379)(2.5153,1.6377)
(2.5223,1.6372)(2.5293,1.6366)(2.5364,1.6360)(2.5434,1.6352)(2.5504,1.6344)
(2.5574,1.6334)(2.5593,1.6332)(2.5644,1.6324)(2.5714,1.6312)(2.5784,1.6300)
(2.5854,1.6286)(2.5925,1.6271)(2.5995,1.6255)(2.6065,1.6237)(2.6067,1.6237)
(2.6541,1.6078)(2.7015,1.5841)(2.7489,1.5514)(2.7963,1.5090)(2.8437,1.4566)
(2.8911,1.3947)(2.9385,1.3244)(2.9859,1.2475)(3.0333,1.1657)(3.0807,1.0814)
(3.1281,0.9967)(3.1755,0.9133)(3.2229,0.8329)(3.2703,0.7566)(3.3176,0.6851)
(3.3650,0.6191)(3.4124,0.5586)(3.4598,0.5035)(3.5072,0.4538)(3.5546,0.4090)
(3.6020,0.3688)(3.6494,0.3328)(3.6968,0.3006)(3.7442,0.2719)(3.7916,0.2463)
(3.8390,0.2234)(3.8864,0.2029)(3.9338,0.1847)(3.9812,0.1683)(4.0286,0.1536)
(4.0760,0.1405)(4.1234,0.1287)(4.1708,0.1181)(4.2182,0.1085)(4.2655,0.0998)
(4.3129,0.0920)(4.3603,0.0849)(4.4077,0.0785)(4.4551,0.0727)(4.5025,0.0674)
(4.5499,0.0625)(4.5973,0.0581)(4.6447,0.0541)(4.6921,0.0504)(4.7395,0.0470)
(4.7869,0.0439)(4.8343,0.0411)(4.8817,0.0384)(4.9291,0.0360)(4.9765,0.0338)
(5.0239,0.0317)(5.0713,0.0298)(5.1187,0.0281)(5.1661,0.0264)(5.2134,0.0249)
(5.2608,0.0235)(5.3082,0.0222)(5.3556,0.0209)(5.4030,0.0198)(5.4504,0.0187)
(5.4978,0.0177)(5.5452,0.0168)(5.5926,0.0159)(5.6400,0.0151)
};
\fill[brown!90!black] (1.3764,3.0746) circle (1.7pt);
\fill[brown!90!black] (2.4171,1.6399) circle (1.7pt);
\end{tikzpicture}
\par\smallskip
\small Linear absorption $\mathcal A_0$ for the 2 examples of Section 9. The dots mark the maxima and, on the right at $\omega=1$, the stationary inflection.
\end{minipage}\end{center}

Both panels use dimensionless units. On the right the derivative at the marked frequency vanishes to second order. The horizontal tangent there is visible more easily in a plot of the derivative, or by the factorization in Section 7. In particular assigning a second resonance frequency by fitting a sum of curves is a different operation from finding a second local maximum.

\section{When do the resonances move apart?}

How does a peak move when we increase the force? We first compute the correction to the periodic response of Section 3 at an arbitrary frequency. For $s=\omega^2$ and $\mu=F^2$ write
\[
 \mathcal B(s,\mu)=\mathcal A_F(\sqrt s)
   =\mathcal B_0(s)+\mu\mathcal B_2(s)+O(\mu^2).
\]
The subscript 2 indicates degree in $F$. This expansion holds with any fixed number of frequency derivatives on compact subintervals of $(0,\infty)$, by the analytic dependence already proved.

\begin{thm}
The first nonlinear correction to the normalized absorption is
\[
 \mathcal B_2(s)=
 \frac{3\alpha\gamma\tau b^4}{2}
 \frac{s^{5/2}Q(s)P(s)}{D(s)^3}.
\]
This formula holds for any odd analytic constitutive law $\Phi'(p)=p-\gamma p^3+O(p^5)$ on the local periodic branch.
\end{thm}

\begin{proof}
At order $F$ the amplitudes of $x,y,p$ per unit force are $G_{11},G_{12}$ and $p_1=-i\omega hG_{12}$. For a real harmonic $Re(ze^{-i\omega t})$ the first amplitude of its cube is $3|z|^2z/4$. Thus at order $F^3$ the polarization equation gives the first amplitude
\[
 \widehat p=-i\omega h\widehat y
      +\frac34\gamma h|p_1|^2p_1 F^3+O(F^5).
\]
The third harmonic generated at this order has zero projection on the first harmonic. On moving the nonlinear part of $\alpha\dot p$ to the right in the second mechanical equation we obtain
\[
 \frac{\widehat x}{F}
   =G_{11}+\frac34\alpha\gamma\omega^4
        |hG_{12}|^2(hG_{12})^2F^2+O(F^4).
\]
Now $hG_{12}=-b(Q+i\omega\tau P)/D$. Taking the imaginary part yields the formula. Terms of order 5 in the polarization equation cannot enter this calculation.
\end{proof}

The correction changes sign at each root of $Q$ and of $P$. The change in the height of a simple peak is obtained just by evaluating $\mathcal B_2$ there, since $\mathcal B_0'$ vanishes. The motion of the peak itself involves a different polynomial,
\[
 Z(s)=s(QP)'(s)-2Q(s)P(s).
\]
Writing $\Delta_K=ac-b^2$ and $S_K=a+c$, we get the quartic
\[
 Z(s)=2(1+\alpha)s^4-\big((2+\alpha)S_K+\alpha a\big)s^3
              +\Delta_K(2S_K+\alpha a)s-2\Delta_K^2.
\]
There is no term in $s^2$. This cancellation will allow us to locate all its positive roots.

\begin{prop}
Suppose $s_0>0$ is a simple root of $H$. There is an analytic stationary point $s(\mu)$ with $s(0)=s_0$ and
\[
 s'(0)=-\frac{3\gamma b^2s_0 Z(s_0)}{D(s_0)H'(s_0)}.
\]
At a simple maximum the signs of the initial changes of frequency and height are those of $Z$ and $QP$, respectively, evaluated at $s_0$.
\end{prop}

\begin{proof}
At the root, $sD'/D=3/2$. Differentiation gives
\[
 \mathcal B_0''(s_0)=\frac{\alpha\tau b^2\sqrt{s_0}}{2D(s_0)^2}H'(s_0),
 \qquad
 \mathcal B_2'(s_0)=\frac{3\alpha\gamma\tau b^4 s_0^{3/2}}{2D(s_0)^3}Z(s_0).
\]
The implicit function theorem applied to $\partial_s\mathcal B=0$ gives the quotient $-\mathcal B_2'/\mathcal B_0''$. At a maximum $H'(s_0)<0$. Taking the positive square root of the location does not change the sign of its derivative.
\end{proof}

There is an immediate experimental limitation on this calculation. A change of units for the displacement changes the numerical value of $\gamma$. In fact, dividing $x,y,p$ by $F$ in the full equations leaves the nonlinear parameter $\gamma F^2$ and its square. The sign test survives an unknown positive conversion between the applied tilt and the modal force. Predicting the size of the displacement of a peak requires this conversion.

\medskip
\noindent{\em An interval of relaxation times.}
The preceding sign test involves solving an equation of degree 5 for each relaxation time. We give an interval of times where the 2 signs can be decided together using just the quartic. Denote the increasing positive roots of $P$ by $p_1,p_2$ and those of $Q$ by $q_1,q_2$. In particular $p_1=\Omega_-^2$ and $p_2=\Omega_+^2$.

\begin{lem}
The polynomial $Z$ has exactly $3$ positive roots $z_1,z_2,z_3$, all simple. Their order is
\[
 0<q_1<z_1<p_1<z_2<q_2<z_3<p_2.
\]
At the $2$ outer roots $u_i=z_iQ'(z_i)/Q(z_i)$ satisfies $u_i>2$.
\end{lem}

\begin{proof}
Since $P(0)>0$ and $P(a)<0$, we have $p_1<a<p_2$. The values $Q(p_j)=-\alpha p_j(a-p_j)$ have opposite signs and $Q(a)<0$. Thus $q_1<p_1<a<q_2<p_2$. At $q_1,p_1,q_2,p_2$ the signs of $Z$ are successively $-,+,-,+$, by evaluating the derivative of the vanishing factor. The coefficient signs of the quartic give at most 3 positive roots by Descartes' rule, proving the ordering and simplicity.

At a root of $Z$ we have $sQ'/Q+sP'/P=2$. At $z_1$ both terms of $sP'/P=\sum_j s/(s-p_j)$ are negative. At $z_3$ both terms of $sQ'/Q=\sum_j s/(s-q_j)$ exceed 1. This proves both inequalities.
\end{proof}

For $i=1,3$ define 2 positive times, independent of $\tau$, by
\[
 T_i=\frac{|Q(z_i)|}{\sqrt{z_i}\,|P(z_i)|}
         \sqrt{\frac{4u_i-3}{4u_i-7}} .
\]
They depend on the 2 conservative modes and their coupling to the polarization. The square root factor takes account of the frequency dependence of the numerator and of the dissipative part of the denominator.

\begin{thm}
Whenever $T_3<\tau<T_1$ the linear response has exactly $2$ simple maxima. As $F^2$ increases from zero, the lower frequency decreases and the upper frequency increases. In the limit $\alpha\downarrow0$ we have
\[
 T_1\longrightarrow\frac1{\Omega_-},\qquad
 T_3\longrightarrow\frac1{\Omega_+}.
\]
In particular, for fixed $\Omega_-<1/\tau<\Omega_+$ the conclusions hold for all sufficiently small positive $\alpha$.
\end{thm}

\begin{proof}
At $z_i$ the respective logarithmic derivatives multiplied by $s$ of $Q$ and $P$ are $u_i$ and $2-u_i$. Consequently
\[
 H(z_i)=(3-4u_i)Q(z_i)^2+(4u_i-7)\tau^2z_iP(z_i)^2.
\]
The sign is that of $\tau^2-T_i^2$. Under the stated inequalities $H$ has signs $+,-,+,-$ at $0,z_1,z_3$ and infinity. Theorem 5.2 gives exactly 1 simple root in each intervening interval. The first and last are maxima. Since $Z$ is negative before $z_1$ and positive after $z_3$, the assertion on their motion follows.

For the limit consider one root $p$ of $P$ and the nearby root $q$ of $Q$. We have
\[
 q=p+\alpha\frac{p(a-p)}{P'(p)}+O(\alpha^2),
\]
where the displayed correction is strictly negative. On $[q,p]$ write $QP=(s-q)(s-p)W(s)$ with $W,W'$ bounded and $W$ bounded away from zero as $\alpha\to0$. Substituting in $Z=0$ gives $2z-p-q=O((p-q)^2)$ at the intervening root. Thus $Q(z)/P(z)\to-1$ and $zQ'(z)/Q(z)\to+\infty$. The formula for $T_i$ now yields both limits.
\end{proof}

The interval in the theorem is sufficient. When a time falls outside it one can use the signs at the actual maxima. A more precise calculation near weak coupling gives both the size of the shift and its dependence on the fraction of the mode carried by the density.

\begin{prop}
Let $\Omega^2$ be either eigenvalue of $K$ with real unit eigenvector $(v,w)^t$, and put $z=\tau\Omega$. At fixed $\tau>0$ the linear peak near $\Omega$ is simple for small $\alpha>0$. Its continued frequency $\omega_{\rm pk}(\mu)$ satisfies
\[
 \omega_{\rm pk}(0)=\Omega-\frac{\alpha\Omega w^2}{2(1+z^2)}+O(\alpha^2),
 \qquad
 \omega_{\rm pk}'(0)=-\frac{3\gamma v^2(1-z^2)}
 {8\alpha\Omega z^2(1+z^2)}+O(1).
\]
The derivatives in force squared are taken before sending $\alpha$ to zero.
\end{prop}

\begin{proof}
Write $\omega=\Omega+\alpha\xi$, $h_0=(1-iz)^{-1}$ and
\[
 \zeta=-2\Omega\xi-\Omega^2 w^2 Re(h_0),\qquad
 \Gamma=\Omega^2w^2 Im(h_0)>0.
\]
The eigenvector coordinates are both nonzero since $b>0$. In the eigenbasis of $K$ the other diagonal entry of the inverse resolvent stays away from zero, and the off-diagonal entries are $O(\alpha)$. Eliminating the other coordinate gives
\[
 \alpha G(\omega)=\frac{1}{\zeta-i\Gamma}
       \begin{pmatrix}v^2&vw\\vw&w^2\end{pmatrix}+O(\alpha)
\]
on compact $\xi$ intervals, also after twice differentiating in $\xi$. Indeed the first diagonal entry before inversion is $\alpha(\zeta-i\Gamma)+O(\alpha^2)$ and the elimination changes it by $O(\alpha^2)$.

It follows that $\alpha\mathcal A_0$ tends to $v^2\Gamma/(\zeta^2+\Gamma^2)$, with simple maximum at $\zeta=0$. The implicit function theorem gives $\zeta=O(\alpha)$ at the continued maximum and the stated location. By the cubic calculation the limit of $\alpha^3\mathcal B_2(\omega^2)$ is
\[
 \frac{3\gamma\Omega^4v^4w^4}{4}|h_0|^2
       \frac{Im\big(h_0^2(\zeta+i\Gamma)^2\big)}{(\zeta^2+\Gamma^2)^3}.
\]
At zero its first derivative in $\zeta$ is
$3\gamma\Omega^4v^4w^4|h_0|^2 Re(h_0^2)/(2\Gamma^5)$,
whereas the limiting linear response has second derivative $-2v^2/\Gamma^3$. Taking the negative quotient with the scaling factors and using $\partial_\omega=-(2\Omega/\alpha)\partial_\zeta$ gives
\[
 -\frac{3\gamma v^2}{8\alpha\Omega}
       \frac{|h_0|^2 Re(h_0^2)}{Im(h_0)^2}+O(1).
\]
Substitution of $h_0$ finishes the proof.
\end{proof}

The factor $Re(h_0^2)$ explains the change of direction. The phase lag of a first order relaxation is $\arctan z$. In the cubic correction the phase occurs twice, so that its cosine changes sign at a lag of $\pi/4$. At $z=1$ the leading term vanishes. The finite strength test still applies there. The factor $1/\alpha$ also cautions against extrapolating a small force expansion to fixed force and vanishing damping.

\section{The appearance of a second peak}

The calculation at a simple maximum divides by $H'$. We now go to a point where $H'=0$. A useful way to find such a point is to choose time units with $a=1$ and ask for a stationary inflection at $s=1$. At this value $P=Q=-b^2$, which simplifies the equations considerably.

Write $L=\tau^2$ and let $U=b^2$. The equation $H(1)=0$ yields
\[
 c=1+\frac{\alpha+(3+L)U/4}{1+L}.
\]
Putting $\alpha=jU$, the equation $H'(1)=0$ then yields
\[
 U=\frac{32(1+L)^2}{16j^2L-32j+3(L^2+6L+1)} .
\]
These identities follow by substitution into $3D-2sD'$ and $D'-2sD''$. They provide a family of candidates, subject to positivity of $U,c-U$ and to the direction of the perturbation. The choice $j=5$, $L=7/15$ gives particularly simple coefficients.

\begin{thm}
Fix the dimensionless parameters
\[
 a=1,\qquad b=\frac43,\qquad c=\frac{73}{9},\qquad
 \alpha=\frac{80}{9},\qquad \gamma=1,\qquad L_0=\frac7{15}.
\]
For $L>L_0$ sufficiently close to $L_0$ the linear response has exactly $1$ maximum. In a neighborhood of $s=1$ a new minimum and maximum are born as $\mu=F^2$ crosses an analytic threshold
\[
 \mu_*(L)=\frac{352}{27}(L-L_0)+O((L-L_0)^2).
\]
The original peak moves to lower frequency. The new peak moves to higher frequency just above threshold.
\end{thm}

\begin{proof}
We have $ac-b^2=19/3>0$. At $L=L_0$ direct expansion gives
\[
 H(s)=-\frac{(s-1)^2}{405}
       (1323s^3+183451s^2-12711s-48735).
\]
The cubic has exactly 1 positive root by its coefficient signs. It lies between $0.550$ and $0.551$, by substitution, and is a simple maximum of the linear response. At these parameters
\[
 Z(s)=\frac2{81}(801s^4-4378s^3+6954s-3249).
\]
This polynomial is negative on the indicated interval, as is seen by replacing $s$ by the upper endpoint in the positive terms and by the lower endpoint in the negative term of degree 3. Thus the original peak moves down by Section 6, and the same is true for nearby $L,\mu$ by continuity.

For the other stationary points use the function
\[
 \mathcal J(s,L,\mu)=\frac{2D(s)^2}{\alpha\sqrt L\, b^2\sqrt s}
                   \,\partial_s\mathcal B(s,\mu).
\]
The dependence of $D,\mathcal B$ on $L$ is understood. This function is analytic near $(1,L_0,0)$ and has the sign of the slope. At $\mu=0$ it equals $H$. At a zero of $H$ its $\mu$ derivative is $3b^2s Z/D$, using the derivative calculation of Section 6, which is valid also at a multiple zero. At our point we find
\[
 \mathcal J=\mathcal J_s=0,\qquad \mathcal J_{ss}=-\frac{246656}{405},\qquad
 \mathcal J_L=-\frac{1280}{27},\qquad \mathcal J_\mu=\frac{40}{11}.
\]
In particular $Z(1)=256/81>0$. First solve $\mathcal J_s=0$ locally for $s=s_c(L,\mu)$. It gives a strict local maximum of $\mathcal J$. Its value has derivatives $\mathcal J_L,\mathcal J_\mu$ at the point, and hence vanishes on an analytic curve $\mu=\mu_*(L)$ with derivative $-\mathcal J_L/\mathcal J_\mu=352/27$.

For $\mu$ just below this curve the maximum of $\mathcal J$ is negative. Just above, strict concavity gives 2 simple zeros in the chosen neighborhood. The signs in increasing order are $-,+,-$, giving first a minimum and then a maximum of the response. For the linear assertion at $L>L_0$, the leading and constant coefficients of $H$ stay away from zero. Its positive roots therefore stay in a compact subinterval of $(0,\infty)$ and can only approach the roots already listed. This excludes any further linear peaks.

At a point on the curve write $s_*=s_c(L,\mu_*(L))$ and evaluate the derivatives there. Solving $\mathcal J=0$ first for $\mu$ as a function of $s$ gives a nondegenerate quadratic minimum. Taylor expansion and inversion give
\[
 s_\pm=s_*\pm\sqrt{\frac{-2\mathcal J_\mu}{\mathcal J_{ss}}}\sqrt{\mu-\mu_*(L)}
             +O(\mu-\mu_*(L)).
\]
Indeed, after factoring $(s-s_*)^2$ the remaining analytic factor is positive and has an analytic square root. The upper branch is therefore strictly increasing just above threshold.
\end{proof}

The proof concerns a whole family of fixed gases in the reduced description. One first chooses $L$ and then varies only the forcing. The second feature can be particularly difficult to observe because its height relative to the adjacent minimum grows much more slowly than its width.

\begin{cor}
For the parameters of the theorem let $\Delta=\mu-\mu_*(L)>0$ and let $s_-,s_+$ be the new minimum and maximum. At fixed $L$ near $L_0$ the contrast satisfies
\[
 \mathcal B(s_+,\mu)-\mathcal B(s_-,\mu)
  =\frac43\,\frac{\alpha\sqrt L\, b^2\sqrt{s_*}}{2D(s_*)^2}\,
      \mathcal J_\mu\sqrt{\frac{-2\mathcal J_\mu}{\mathcal J_{ss}}}\,\Delta^{3/2}
      +O(\Delta^2).
\]
All derivatives on the right are taken on the threshold curve. In particular the leading coefficient is positive.
\end{cor}

\begin{proof}
Integrate $\partial_s\mathcal B$ between the stationary points and set $s=s_*+\sqrt\Delta\,v$. On bounded $v$ intervals,
\[
 \mathcal J(s,L,\mu)=\Delta\big(\mathcal J_\mu+\mathcal J_{ss}v^2/2\big)+O(\Delta^{3/2}).
\]
The endpoints in $v$ converge to the 2 roots of the quadratic with errors $O(\sqrt\Delta)$. Integrating the quadratic between its roots and replacing the smooth prefactor by its value at $s_*$ proves the formula.
\end{proof}

The following graphs show how the factor $4/3$ arises. To place the stationary points at $-1$ and $1$ in the limit, use the new coordinate
\[
 v=\frac{s-s_*}{\sqrt{-2\mathcal J_\mu\Delta/\mathcal J_{ss}}}.
\]
Divide the slope by its leading value at the center. For the response subtract its value at the center and divide by the same slope scale times the horizontal scale.

\begin{center}\begin{minipage}{0.96\linewidth}
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {Slope near threshold};
\draw[black!14] (0.0000,0.2157) -- (5.6400,0.2157);
\node[left] at (0.0000,0.2157) {$ -3 $};
\draw[black!14] (0.0000,0.9349) -- (5.6400,0.9349);
\node[left] at (0.0000,0.9349) {$ -2 $};
\draw[black!14] (0.0000,1.6540) -- (5.6400,1.6540);
\node[left] at (0.0000,1.6540) {$ -1 $};
\draw[black!14] (0.0000,2.3732) -- (5.6400,2.3732);
\node[left] at (0.0000,2.3732) {$ 0 $};
\draw[black!14] (0.0000,3.0923) -- (5.6400,3.0923);
\node[left] at (0.0000,3.0923) {$ 1 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ -2 $};
\draw[black!60] (1.4100,0.0000) -- ++(0,-.08) node[below,black] {$ -1 $};
\draw[black!60] (2.8200,0.0000) -- ++(0,-.08) node[below,black] {$ 0 $};
\draw[black!60] (4.2300,0.0000) -- ++(0,-.08) node[below,black] {$ 1 $};
\draw[black!60] (5.6400,0.0000) -- ++(0,-.08) node[below,black] {$ 2 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$v$};
\draw[line width=1.05pt,blue!80!black] plot coordinates {
(0.0000,0.2157)(0.0881,0.3927)(0.1762,0.5641)(0.2644,0.7298)(0.3525,0.8899)
(0.4406,1.0445)(0.5287,1.1933)(0.6169,1.3366)(0.7050,1.4743)(0.7931,1.6063)
(0.8812,1.7327)(0.9694,1.8535)(1.0575,1.9687)(1.1456,2.0782)(1.2337,2.1822)
(1.3219,2.2805)(1.4100,2.3732)(1.4981,2.4603)(1.5862,2.5417)(1.6744,2.6176)
(1.7625,2.6878)(1.8506,2.7524)(1.9387,2.8114)(2.0269,2.8648)(2.1150,2.9126)
(2.2031,2.9547)(2.2912,2.9912)(2.3794,3.0221)(2.4675,3.0474)(2.5556,3.0671)
(2.6437,3.0811)(2.7319,3.0895)(2.8200,3.0923)(2.9081,3.0895)(2.9962,3.0811)
(3.0844,3.0671)(3.1725,3.0474)(3.2606,3.0221)(3.3487,2.9912)(3.4369,2.9547)
(3.5250,2.9126)(3.6131,2.8648)(3.7012,2.8114)(3.7894,2.7524)(3.8775,2.6878)
(3.9656,2.6176)(4.0537,2.5417)(4.1419,2.4603)(4.2300,2.3732)(4.3181,2.2805)
(4.4062,2.1822)(4.4944,2.0782)(4.5825,1.9687)(4.6706,1.8535)(4.7588,1.7327)
(4.8469,1.6063)(4.9350,1.4743)(5.0231,1.3366)(5.1113,1.1933)(5.1994,1.0445)
(5.2875,0.8899)(5.3756,0.7298)(5.4638,0.5641)(5.5519,0.3927)(5.6400,0.2157)
};
\fill[brown!90!black] (1.4100,2.3732) circle (1.7pt);
\fill[brown!90!black] (4.2300,2.3732) circle (1.7pt);
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {Change in absorption};
\draw[black!14] (0.0000,0.4971) -- (5.6400,0.4971);
\node[left] at (0.0000,0.4971) {$ -0.6 $};
\draw[black!14] (0.0000,1.6900) -- (5.6400,1.6900);
\node[left] at (0.0000,1.6900) {$ 0 $};
\draw[black!14] (0.0000,2.8829) -- (5.6400,2.8829);
\node[left] at (0.0000,2.8829) {$ 0.6 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ -2 $};
\draw[black!60] (1.4100,0.0000) -- ++(0,-.08) node[below,black] {$ -1 $};
\draw[black!60] (2.8200,0.0000) -- ++(0,-.08) node[below,black] {$ 0 $};
\draw[black!60] (4.2300,0.0000) -- ++(0,-.08) node[below,black] {$ 1 $};
\draw[black!60] (5.6400,0.0000) -- ++(0,-.08) node[below,black] {$ 2 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$v$};
\draw[black!40,dashed] (1.4100,0.0000) -- (1.4100,0.3645);
\draw[black!40,dashed] (4.2300,0.0000) -- (4.2300,3.0155);
\draw[line width=1.05pt,magenta!85!black] plot coordinates {
(0.0000,3.0155)(0.0881,2.6581)(0.1762,2.3307)(0.2644,2.0325)(0.3525,1.7625)
(0.4406,1.5196)(0.5287,1.3030)(0.6169,1.1116)(0.7050,0.9444)(0.7931,0.8006)
(0.8812,0.6791)(0.9694,0.5789)(1.0575,0.4991)(1.1456,0.4388)(1.2337,0.3969)
(1.3219,0.3724)(1.4100,0.3645)(1.4981,0.3721)(1.5862,0.3943)(1.6744,0.4300)
(1.7625,0.4784)(1.8506,0.5384)(1.9387,0.6092)(2.0269,0.6896)(2.1150,0.7787)
(2.2031,0.8756)(2.2912,0.9794)(2.3794,1.0889)(2.4675,1.2033)(2.5556,1.3216)
(2.6437,1.4428)(2.7319,1.5659)(2.8200,1.6900)(2.9081,1.8141)(2.9962,1.9372)
(3.0844,2.0584)(3.1725,2.1767)(3.2606,2.2911)(3.3487,2.4006)(3.4369,2.5044)
(3.5250,2.6013)(3.6131,2.6904)(3.7012,2.7708)(3.7894,2.8416)(3.8775,2.9016)
(3.9656,2.9500)(4.0537,2.9857)(4.1419,3.0079)(4.2300,3.0155)(4.3181,3.0076)
(4.4062,2.9831)(4.4944,2.9412)(4.5825,2.8809)(4.6706,2.8011)(4.7588,2.7009)
(4.8469,2.5794)(4.9350,2.4356)(5.0231,2.2684)(5.1113,2.0770)(5.1994,1.8604)
(5.2875,1.6175)(5.3756,1.3475)(5.4638,1.0493)(5.5519,0.7219)(5.6400,0.3645)
};
\fill[brown!90!black] (1.4100,0.3645) circle (1.7pt);
\fill[brown!90!black] (4.2300,3.0155) circle (1.7pt);
\end{tikzpicture}
\par\smallskip
\small The leading profiles $1-v^2$ and $v-v^3/3$ after centering and rescaling. The 2 dots on the right differ in height by $4/3$.
\end{minipage}\end{center}

At $L=L_0$ the effect can be seen with arbitrarily small forcing. In the variable $s$ the predicted half separation divided by $|F|$ tends to
\[
 \sqrt{\frac{2(40/11)}{246656/405}}=\frac{45}{\sqrt{169576}}
       =0.10927739\ldots .
\]
This is a test of the nonlinear calculation at a double root, where the ordinary perturbation formula for a peak would be singular. The construction is local in frequency. We make no assertion about all periodic solutions at large drive.

\medskip
\noindent{\em Can the coupling be small?}
The example above has $\alpha=80/9$. With a fixed matrix $K$ the peaks become well separated as $\alpha$ tends to zero, in the sense that their widths tend to zero while their distance stays positive. There is another possibility. We can make the distance between the conservative frequencies tend to zero as well.

\begin{thm}
For every sufficiently small $\varepsilon>0$ take
\[
 a=\gamma=1,\qquad c=1+70\varepsilon,\qquad
 b=\sqrt{75}\,\varepsilon,\qquad \alpha=68\varepsilon.
\]
There is a critical squared time
\[
 L_c(\varepsilon)=\frac1{50}+\frac{283}{240}\varepsilon+O(\varepsilon^2)
\]
such that for $L$ slightly above $L_c(\varepsilon)$ the linear response has exactly $1$ maximum. Increasing $F^2$ through a small positive threshold creates a second maximum at higher frequency. Just above threshold the original peak moves down and the new one moves up.
\end{thm}

\begin{proof}
The matrix tends to the identity and is positive definite for small $\varepsilon$. Set $s=1+\varepsilon x$. The choice of coefficients gives
\[
 P=\varepsilon^2 p,\quad Q=\varepsilon^2 q,\qquad
 p=x^2-70x-75,\qquad q=x^2-2x-75+68\varepsilon x^2 .
\]
Put $D=\varepsilon^4 W$, $H=\varepsilon^3 U$ and $Z=\varepsilon^3 V$. Direct substitution gives polynomials regular at $\varepsilon=0$,
\[
 W=q^2+Lsp^2,\qquad U=3\varepsilon W-2sW_x,\qquad
 V=s(pq)_x-2\varepsilon pq .
\]
The reason for the choice of parameters is the factorization at $\varepsilon=0$, $L=1/50$,
\[
 U=-\frac{204}{25}(x-5)^2(x+5),\qquad V(-5)=-400,\qquad V(5)=400 .
\]
At $x=5$ we have $U_{xx}=-816/5$, $U_L=-96000$ and $U_\varepsilon=113200$. Thus $U=U_x=0$ determines analytic functions $x_c(\varepsilon)$ and $L_c(\varepsilon)$ with $x_c(0)=5$. Differentiating $U=0$ gives $L_c'(0)=-U_\varepsilon/U_L=283/240$. There is also a simple maximum at $x=-5+O(\varepsilon)$, where $V<0$. These roots exhaust the positive roots in $s$, counted with multiplicity, by Theorem 5.2.

At the double root the slope function $\mathcal J$ from Theorem 7.1 satisfies
\[
 \mathcal J_{ss}=\varepsilon U_{xx}<0,\qquad
 \mathcal J_L=\varepsilon^3 U_L<0,\qquad
 \mathcal J_\mu=225\varepsilon s V/W>0.
\]
Fix such an $\varepsilon$. Increasing $L$ through $L_c$ removes the double root, and the argument of Theorem 7.1 gives a positive threshold in $\mu$ with derivative $-\mathcal J_L/\mathcal J_\mu$ at $L_c$. At threshold the new pair splits with its upper branch increasing. At the old maximum $Z<0$, giving the other direction by Proposition 6.2 and continuity.
\end{proof}

There is no uniformity in $\varepsilon$ in the choice of the interval of $L$. In fact $W=6800$ at the limiting double root, so the slope of the threshold $\mu_*(L)$ there, for fixed small $\varepsilon$, is $(21760/3)\varepsilon^2+O(\varepsilon^3)$. This collapse of scales distinguishes the example from the fixed matrix limit in Proposition 6.5.

\section{Potassium in a flat box}

We return to the potassium experiment of Christodoulou et al.~\cite{Cam}. The box dimensions, density and interaction strength give natural units for the speed, frequency and applied force. Estimating the relaxation time requires additional information about the vortex pairs. We examine how much the estimate depends on the bare stiffness and the diffusion constant.

\medskip
\noindent{\em The experimental scales.}
For a gas of $^{39}{\rm K}$ let $\widetilde g$ be the dimensionless coupling and $L_y$ the length of the box along the force. With $\mu_B$ denoting the mean field interaction energy, put
\[
 \mu_B=\frac{\hbar^2\widetilde g n}{m},\quad
 c_B=\sqrt{\frac{\mu_B}{m}},\quad
 k=\frac{\pi}{L_y},\quad
 \omega_B=kc_B,\quad
 T_0=\frac{2\pi\hbar^2 n}{mk_B\log(380/\widetilde g)}.
\]
The logarithm uses the weak coupling critical phase space density of Prokof'ev, Ruebenacker and Svistunov~\cite{PRS}. We follow~\cite{Cam,SM} in using $T_0$ as a reference scale. The table uses $m=38.9637$ atomic mass units and rounded central values of the box parameters in~\cite{Cam}.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|r|l|r|}
\hline
Quantity & Value & Quantity & Value\\
\hline
$n$ & $3.0\,\mu{\rm m}^{-2}$ & $T_0$ & $36.75$ nK\\
$\widetilde g$ & $0.64$ & $\mu_B/k_B$ & $23.90$ nK\\
$L_y$ & $33\,\mu{\rm m}$ & $c_B$ & $2.258$ mm/s\\
$k$ & $0.0952\,\mu{\rm m}^{-1}$ & $\omega_B/(2\pi)$ & $34.22$ Hz\\
\hline
\end{tabular}
\end{center}

The experimental estimate of the transition temperature was $42(4)$ nK, compared with $37(6)$ nK for the reference scale~\cite{Cam}. A frequency quoted in Hz must be multiplied by $2\pi$ when comparing it with $1/\tau$. For instance, if $\Omega_-/\omega_B=0.8$ and $\Omega_+/\omega_B=1.5$, the weak coupling separation condition becomes approximately
\[
 3.10\ {\rm ms}<\tau<5.81\ {\rm ms}.
\]
This is a conditional interval. Neither the 2 unrelaxed frequencies nor the time $\tau$ have been extracted from the data in making this conversion.

\medskip
\noindent{\em The applied tilt.}
Take $-L_y/2<z<L_y/2$ and let the displacement be $x(t)\cos(kz)$. It vanishes at the walls. The density perturbation divided by the equilibrium density is $kx(t)\sin(kz)$ and the center of mass displacement is $2x(t)/\pi$. A uniform force per atom of amplitude $F_0$ projects onto this mode with acceleration
\[
 F=\frac{F_0}{m}\,
     \frac{\int_{-L_y/2}^{L_y/2}\cos(kz)\,dz}
          {\int_{-L_y/2}^{L_y/2}\cos^2(kz)\,dz}
   =\frac{4F_0}{\pi m}.
\]
Consequently the center of mass sine amplitude per unit applied acceleration is $8\mathcal A_F/\pi^2$ in the single spatial mode approximation. This accounts for the geometrical factor in the sum rule of~\cite{Cam}. A change of time origin converts the sine drive used there to a cosine drive.

For a potential difference $V_0$ between the walls, as in~\cite{SM}, one has $F_0=V_0/L_y$. In length units $1/k$ and time units $1/\omega_B$ the modal force and the dimensionless nonlinear coefficient become
\[
 \frac{kF}{\omega_B^2}=\frac4{\pi^2}\frac{V_0}{\mu_B},
 \qquad \gamma_{\rm dim}=\gamma c_B^2 .
\]
This conversion uses the first spatial mode only. At large force the discarded modes and changes in the underlying thermodynamic state may become important.

Singh and Mathey~\cite{SM} use $L_y=32\,\mu{\rm m}$ and the same nominal $n,\widetilde g$. They vary the driving strength at $T/T_0=0.54$, about $20$ nK on the above scale. The lower fitted frequency stays near $0.8\omega_B$ up to $V_0/\mu_B$ about $0.6$, then falls to $0.62\omega_B$ at $V_0/\mu_B=1.5$. The upper peak is resolved above about $0.7$ in the same force units and its fitted frequency increases. Near the transition they also compare periodic driving with a step pulse and with the equilibrium dynamic structure factor. Changing the probe and changing the strength of a fixed probe are distinct experiments.

We will use the force sweep as a qualitative test. In particular we need to distinguish the first measurable motion of a peak from its behavior over the entire sweep.

\medskip
\noindent{\em A constraint from the bare stiffness.}
One might try to eliminate a parameter by starting at the universal jump and running the static recursion backwards. There is a useful check on this procedure. In the following assertion we use the infinite plane recursion and regard the formula for the critical density as an input.

\begin{prop}
Write $\mathcal D_c=\log(380/\widetilde g)>4$, $J_m=\mathcal D_c/(2\pi)$ and assume $Y(0)=e^{-\lambda J(0)}$ with $\lambda>0$. At the critical endpoint $J_\infty=2/\pi$ the required bare stiffness $J_0$ is the unique solution above $2/\pi$ of
\[
 e^{-2\lambda J_0}=f(J_0),\qquad
 f(J)=\frac{\log(\pi J/2)+2/(\pi J)-1}{2\pi^2}.
\]
The bare fraction is strictly below $1$ precisely when $\lambda>-\log f(J_m)/(2J_m)$.
\end{prop}

\begin{proof}
Divide the equation for $Y^2$ by the equation for $J$ in Section 2. This gives
\[
 \frac{dY^2}{dJ}=\frac{\pi J-2}{2\pi^3J^2}.
\]
Integrating from $J=2/\pi$, $Y=0$ gives $f$. It is strictly increasing above $2/\pi$ and tends to infinity, whereas the exponential decreases to zero. At the assumed critical phase space density, $J_0=\hbar^2\rho_s^0/(m^2k_BT_0)=rJ_m$. The solution satisfies $J_0<J_m$ exactly when the exponential at $J_m$ is less than $f(J_m)$.
\end{proof}

For the estimate $\lambda=\pi^2/4$ used by Wu, Zhang and Zhai~\cite{WZZ} following Minnhagen and Nyl\'en~\cite{MN} we get $J_0=1.054630\ldots$. At $\widetilde g=0.64$ this prescription gives
\[
 J_m=1.016436\ldots,\qquad r=1.037576\ldots,\qquad
 -\frac{\log f(J_m)}{2J_m}=2.629199\ldots .
\]
The resulting $r$ exceeds 1. Equivalently, at this fixed $\lambda$ the admissibility condition would require $\widetilde g<380e^{-2\pi J_0}=0.50345\ldots$. The inconsistency concerns the joint extrapolation of the core estimate, the infinite plane recursion and the weak coupling density formula to the nominal potassium coupling. It would be inappropriate to infer a bare fraction for the experiment by this procedure. The comparison in~\cite{WZZ} used a different coupling. An independent determination of the linear response would avoid this particular extrapolation.

\medskip
\noindent{\em A diffusion scale.}
Can a vortex pair in a potassium box respond on the time scale of the 2 sound modes? The microscopic calculation of Mehdi, Hope, Szigeti and Bradley~\cite{MHSB} gives a vortex diffusivity of order $10^{-2}\hbar/m$ at the transition for typical parameters of weakly interacting planar gases. We use this as a scale. Its value for the potassium sample and its temperature dependence are unknown here.

There is an independent way to see the sensitivity to the core estimate. Wu, Zhang and Zhai~\cite{WZZ} use $\frac12\log(2D_v/(\omega_0 d^2))=-1.18$ in their comparison with rubidium at $\widetilde g=0.16$. For orientation only, transplant this dimensionless number to $\omega_0=\omega_B$ in the potassium box. With $d_B=\hbar/(mc_B)=1/\sqrt{\widetilde g n}$ we get
\[
 \frac{mD_v}{\hbar}=\frac{\pi d^2}{2L_y d_B}\,e^{-2.36}.
\]
Putting $d=d_B$ or $2d_B$ gives $0.00324$ or $0.01297$ respectively. Even a factor of $2$ in the core diameter matters.

We use $d=d_B=0.722\,\mu{\rm m}$ to the indicated precision and $R=L_y=33\,\mu{\rm m}$. Take $\eta=2\pi J$, $Y(0)=\exp(-\pi^2J_0/4)$ and vary the initial stiffness $J_0=J(0)$. For these separate initial conditions the invariant from Proposition 8.1 gives $f(J_\infty)=f(J_0)-Y(0)^2$. We use the root $J_\infty>2/\pi$. The cutoff increment is $\delta_R=J_0/J(\log(R/d))-1$.

For reproducibility, in $\xi=\log(l/d)$ the dimensionless operator is
\[
 \mathcal L_0=\frac{d^2}{2D_v}\mathcal L
 =e^{-2\xi}\left(-\partial_\xi^2+(\eta-2)\partial_\xi+\eta\right).
\]
Solve $\mathcal L_0 u=1$ with reflecting ends and average with weight $Y^2\,d\xi$. With $m_1=M_Ru$ and $D_*=mD_v/\hbar$ we have
\[
 \omega_B\tau_R=\frac{\pi d}{2L_y D_*}m_1,\qquad
 \frac{Var(\Theta)}{2\tau_R^2}=\frac{M_R(u^2)-m_1^2}{2m_1^2}.
\]
The second expression bounds the error at $\omega\tau_R=1$. The actual error in the next table is $|M_R g-(1+i)/2|$, obtained by solving $(\mathcal L_0-i/m_1)g=\mathcal L_0 1$. We set $D_*=0.01$ for the time column.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|r|}
\hline
$J_0$ & $\pi J_\infty$ & $\delta_R$ & $\omega_B\tau_R$ & Error & Bound\\
\hline
$1.10$ & $2.680$ & $0.2882$ & $6.3541$ & $0.4625$ & $11.1814$\\
$1.20$ & $3.339$ & $0.1290$ & $1.2422$ & $0.1648$ & $5.7241$\\
$1.22$ & $3.445$ & $0.1126$ & $1.0846$ & $0.1314$ & $3.9803$\\
$1.30$ & $3.826$ & $0.0676$ & $0.7779$ & $0.0606$ & $0.8906$\\
$1.40$ & $4.240$ & $0.0374$ & $0.6219$ & $0.0295$ & $0.1896$\\
$1.60$ & $4.965$ & $0.0123$ & $0.4758$ & $0.0106$ & $0.0279$\\
\hline
\end{tabular}
\end{center}

The times scale as $1/D_*$. The error and its bound are unchanged under this scaling because the frequency in those columns is itself $1/\tau_R$. For the last row the variance estimate is already useful. For the first row the mean time alone gives a poor approximation. Changing the boundary value solver tolerance from $10^{-6}$ to $10^{-9}$ changes the unrounded entries by less than $10^{-6}$ in units of the larger of $1$ and the entry.

\section{Peak shifts under weak forcing}

Do the relaxation times of Section 8 allow the peaks to move apart? We first apply the sign test of Section 6 and then check the predictions for separated peaks and for a stationary inflection by solving the periodic equations.

For the illustrative frequencies $0.8\omega_B$ and $1.5\omega_B$, Theorem 6.4 gives the limiting condition $2/3<\omega_B\tau_R<1.25$. The table in Section 8 satisfies it at $J_0=1.20,1.22,1.30$. For a prediction at finite coupling one must also specify $\alpha$. To see why, hold $a=c=1.445$, $b=0.805$ in frequency units $\omega_B$, set the dimensionless $\gamma$ to $1$, and take $T/T_0=0.54$ for the conversion
\[
 r=\frac{2\pi J_0}{\log(380/\widetilde g)}\frac{T}{T_0},\qquad
 \alpha=\frac{\delta_R}{1-r}.
\]
Here and below frequencies are in units $\omega_B$, displacements in units $1/k$ and forces in units $\omega_B^2/k$. The derivatives are with respect to the squared dimensionless force at zero. We use the actual roots of $H$ and the formula of Proposition 6.2.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|}
\hline
$J_0$ & $\alpha$ & Lower slope & Upper slope\\
\hline
$1.20$ & $0.3560$ & $+0.01560$ & $+0.01897$\\
$1.22$ & $0.3200$ & $-0.12899$ & $+0.00853$\\
$1.30$ & $0.2185$ & $-1.24884$ & $-0.08983$\\
\hline
\end{tabular}
\end{center}

Only the middle choice gives opposite shifts. These are sensitivity tests in the reduced equations, with the same conservative frequencies and different assumed bare fractions. They do not form a temperature scan. The table shows both why the diffusion scale is of interest and why a measurement of the signs alone would not determine $D_v$.

\medskip
\noindent{\em Weak forcing of separated resonances.}
To check the derivatives by direct integration we fix the dimensionless coefficients
\[
 a=c=1.445,\qquad b=0.805,\qquad \alpha=0.1,\qquad \tau=\gamma=1 .
\]
They give $\Omega_-=0.8$ and $\Omega_+=1.5$. The equality of the diagonal entries gives equal density weights in the unperturbed problem. The parameters are chosen for the test and are unrelated to the critical extrapolation above.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|l|r|r|r|}
\hline
Polynomial & First positive root & Second positive root & Third positive root\\
\hline
$H$ & $0.62069653$ & $1.30366176$ & $2.21275445$\\
$Z$ & $0.62394993$ & $1.17183796$ & $2.20028386$\\
\hline
\end{tabular}
\end{center}

The finite strength bounds are $T_3\simeq0.778998$ and $T_1\simeq1.234398$. In particular $\tau$ is between them. The peak frequency derivatives at zero force squared are $-0.78749437$ and $0.14975752$. Both normalized heights decrease initially, since both squared peak frequencies are between the corresponding roots of $Q$ and $P$.

To check these predictions we solve the periodic problem directly. We divide the state $(x,\dot x,y,\dot y,p)$ by $F$ and integrate in phase from 0 to $2\pi$. At $F=0$ the rescaled problem is linear. With $z$ the initial state, write $M(z,\omega)$ for the final state and $I(z,\omega)$ for the sine coefficient accumulated over the period. On the periodic branch the slope used to find an extremum is
\[
 I_\omega+I_z(1-M_z)^{-1}M_\omega .
\]
This follows by differentiating $M(z,\omega)=z$. We solve the 5 periodicity equations and the vanishing slope equation together, using the variational equations for the derivatives.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|}
\hline
$F$ & Lower frequency & Height & Upper frequency & Height\\
\hline
$0$     & $0.7878429602$ & $31.607522$ & $1.4875330064$ & $10.674570$\\
$0.001$ & $0.7878421737$ & $31.595769$ & $1.4875331562$ & $10.674195$\\
$0.002$ & $0.7878398272$ & $31.560627$ & $1.4875336055$ & $10.673071$\\
$0.005$ & $0.7878239264$ & $31.319450$ & $1.4875367527$ & $10.665224$\\
$0.010$ & $0.7877740527$ & $30.521690$ & $1.4875480192$ & $10.637516$\\
\hline
\end{tabular}
\end{center}

At $F=0.001$ the frequency changes divided by $F^2$, calculated before rounding, are $-0.786427$ and $0.149761$. The direct computation uses the full quintic equation. Tightening the relative and absolute integration tolerances from $10^{-9}$ to $10^{-12}$ changes the reported frequencies by less than $2.5\cdot10^{-11}$. We check the signs of the slope on both sides and find all eigenvalues of $M_z$ inside the unit disk at the computed peaks.

\begin{center}\begin{minipage}{0.96\linewidth}
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {Lower peak};
\draw[black!14] (0.0000,0.0939) -- (5.6400,0.0939);
\node[left] at (0.0000,0.0939) {$ -70 $};
\draw[black!14] (0.0000,1.0328) -- (5.6400,1.0328);
\node[left] at (0.0000,1.0328) {$ -50 $};
\draw[black!14] (0.0000,1.9717) -- (5.6400,1.9717);
\node[left] at (0.0000,1.9717) {$ -30 $};
\draw[black!14] (0.0000,2.9106) -- (5.6400,2.9106);
\node[left] at (0.0000,2.9106) {$ -10 $};
\draw[black!14] (0.0000,3.3800) -- (5.6400,3.3800);
\node[left] at (0.0000,3.3800) {$ 0 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ 0 $};
\draw[black!60] (1.1280,0.0000) -- ++(0,-.08) node[below,black] {$ 2 $};
\draw[black!60] (2.2560,0.0000) -- ++(0,-.08) node[below,black] {$ 4 $};
\draw[black!60] (3.3840,0.0000) -- ++(0,-.08) node[below,black] {$ 6 $};
\draw[black!60] (4.5120,0.0000) -- ++(0,-.08) node[below,black] {$ 8 $};
\draw[black!60] (5.6400,0.0000) -- ++(0,-.08) node[below,black] {$ 10 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$10^3 F$};
\draw[line width=1.05pt,blue!80!black] plot coordinates {
(0.0000,3.3800)(0.2820,3.3708)(0.5640,3.3431)(0.8460,3.2971)(1.1280,3.2329)
(1.4100,3.1509)(1.6920,3.0513)(1.9740,2.9346)(2.2560,2.8012)(2.5380,2.6516)
(2.8200,2.4865)(3.1020,2.3064)(3.3840,2.1122)(3.6660,1.9045)(3.9480,1.6841)
(4.2300,1.4519)(4.5120,1.2088)(4.7940,0.9556)(5.0760,0.6933)(5.3580,0.4228)
(5.6400,0.1452)
};
\fill[brown!90!black] (0.0000,3.3800) circle (1.7pt);
\fill[brown!90!black] (0.5640,3.3431) circle (1.7pt);
\fill[brown!90!black] (1.1280,3.2329) circle (1.7pt);
\fill[brown!90!black] (2.8200,2.4865) circle (1.7pt);
\fill[brown!90!black] (5.6400,0.1452) circle (1.7pt);
\end{tikzpicture}\hfill
\begin{tikzpicture}[font=\footnotesize,line cap=round,line join=round]
\node at (2.82,3.7199999999999998) {Upper peak};
\draw[black!14] (0.0000,0.0000) -- (5.6400,0.0000);
\node[left] at (0.0000,0.0000) {$ 0 $};
\draw[black!14] (0.0000,0.8450) -- (5.6400,0.8450);
\node[left] at (0.0000,0.8450) {$ 4 $};
\draw[black!14] (0.0000,1.6900) -- (5.6400,1.6900);
\node[left] at (0.0000,1.6900) {$ 8 $};
\draw[black!14] (0.0000,2.5350) -- (5.6400,2.5350);
\node[left] at (0.0000,2.5350) {$ 12 $};
\draw[black!14] (0.0000,3.3800) -- (5.6400,3.3800);
\node[left] at (0.0000,3.3800) {$ 16 $};
\draw[black!60] (0.0000,0.0000) -- ++(0,-.08) node[below,black] {$ 0 $};
\draw[black!60] (1.1280,0.0000) -- ++(0,-.08) node[below,black] {$ 2 $};
\draw[black!60] (2.2560,0.0000) -- ++(0,-.08) node[below,black] {$ 4 $};
\draw[black!60] (3.3840,0.0000) -- ++(0,-.08) node[below,black] {$ 6 $};
\draw[black!60] (4.5120,0.0000) -- ++(0,-.08) node[below,black] {$ 8 $};
\draw[black!60] (5.6400,0.0000) -- ++(0,-.08) node[below,black] {$ 10 $};
\draw[black!60] (0,3.38) -- (0,0) -- (5.64,0);
\node[below] at (2.82,-.44) {$10^3 F$};
\draw[line width=1.05pt,magenta!85!black] plot coordinates {
(0.0000,0.0000)(0.2820,0.0079)(0.5640,0.0316)(0.8460,0.0712)(1.1280,0.1266)
(1.4100,0.1978)(1.6920,0.2848)(1.9740,0.3877)(2.2560,0.5064)(2.5380,0.6410)
(2.8200,0.7914)(3.1020,0.9577)(3.3840,1.1400)(3.6660,1.3381)(3.9480,1.5521)
(4.2300,1.7821)(4.5120,2.0280)(4.7940,2.2899)(5.0760,2.5677)(5.3580,2.8616)
(5.6400,3.1715)
};
\fill[brown!90!black] (0.0000,0.0000) circle (1.7pt);
\fill[brown!90!black] (0.5640,0.0316) circle (1.7pt);
\fill[brown!90!black] (1.1280,0.1266) circle (1.7pt);
\fill[brown!90!black] (2.8200,0.7914) circle (1.7pt);
\fill[brown!90!black] (5.6400,3.1715) circle (1.7pt);
\end{tikzpicture}
\par\smallskip
\small Peak shifts $10^6[\omega_{\rm pk}(F^2)-\omega_{\rm pk}(0)]$ against the drive. Each curve joins 21 computed maxima. The dots mark the tabulated values.
\end{minipage}\end{center}

\medskip
\noindent{\em A stationary inflection.}
We next use the coefficients of Theorem 7.1 at $L=L_0$. Write $\Delta\mathcal B$ for the height of the new maximum above the adjacent minimum. The last $2$ columns test the predicted powers $\mu^{1/2}$ and $\mu^{3/2}$.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|}
\hline
$F$ & $s_-$ & $s_+$ & $(s_+-s_-)/(2F)$ & $\Delta\mathcal B/F^3$\\
\hline
$0.040$ & $0.99536769$ & $1.00412279$ & $0.109439$ & $0.133865$\\
$0.020$ & $0.99774998$ & $1.00212269$ & $0.109318$ & $0.133287$\\
$0.010$ & $0.99889121$ & $1.00107696$ & $0.109287$ & $0.133143$\\
\hline
Limit & $1$ & $1$ & $0.109277$ & $0.133095$\\
\hline
\end{tabular}
\end{center}

Here the contrast at $F=0.01$ is about $1.33\cdot10^{-7}$. The change in contrast on reducing the integration tolerances from $10^{-10}$ to $10^{-12}$ is below $8\cdot10^{-14}$ in the table. These tolerance comparisons are numerical checks. The existence of the extrema and their limiting separation follow independently from Section 7.

\section{Limits of the model at larger forces}

How far is the weak forcing calculation from the conditions in the potassium box? The acceleration $F_0/m\simeq0.074\,{\rm m}/{\rm s}^2$ reported by Christodoulou et al.~\cite{Cam} gives, with our nominal parameters,
\[
 \frac{V_0}{\mu_B}=\frac{(F_0/m)L_y}{c_B^2}\simeq0.479,\qquad
 F_{\rm box}=\frac{4V_0}{\pi^2\mu_B}\simeq0.19403 .
\]
The table for separated peaks in Section 9 stops at $0.010$. The larger value is about $19$ times as large in amplitude and $376$ times as large in the perturbation parameter. In particular extrapolating the first derivative over this interval needs justification.

We take the separated peaks of Section 9 with $\alpha=0.1$, $\tau=\gamma=1$ and start from rest with the cosine force. Let $\mathcal T=2\pi/\omega$ and write $X=kx$ for the dimensionless displacement, using dimensionless time and frequency. At cycle $N$ we compute
\[
 A^{(N)}=\frac{\omega}{\pi F}\int_{(N-1)\mathcal T}^{N\mathcal T}
                          X(t)\sin(\omega t)\,dt .
\]
Here $F$ denotes the dimensionless acceleration. On a periodic orbit this is the normalized absorption. For a transient it can have either sign since the stored energy changes. We use long integrations to test the equations. These cycle counts have no experimental significance.

We used fourth order Runge-Kutta with $512$ to $4096$ steps per cycle. Halving these counts changes the entries by less than $4\cdot10^{-5}$. At cycle $40000$ the state changes by less than $2.5\cdot10^{-7}$ in maximum norm over a period.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|r|r|r|}
\hline
&\multicolumn{3}{c|}{$F=F_{\rm box}$}&\multicolumn{2}{c|}{$F=0.2$}\\
\hline
$\omega$ & $N=2500$ & $10000$ & $40000$ & $N=2500$ & $40000$\\
\hline
$0.7700$ & $4.133$ & $4.133$ & $4.133$ & $3.988$ & $3.988$\\
$0.7800$ & $6.457$ & $6.457$ & $6.457$ & $6.200$ & $6.200$\\
$0.7876$ & $10.245$ & $10.245$ & $10.245$ & $9.806$ & $9.806$\\
$0.7950$ & $21.601$ & $22.364$ & $22.364$ & $18.953$ & $21.331$\\
$0.7980$ & $-63.873$ & $46.336$ & $46.287$ & $-38.636$ & $44.061$\\
$0.8000$ & $41.454$ & $30.887$ & $30.866$ & $37.913$ & $32.360$\\
$0.8050$ & $6.797$ & $6.797$ & $6.797$ & $6.691$ & $6.691$\\
$0.8100$ & $4.581$ & $4.581$ & $4.581$ & $4.492$ & $4.492$\\
\hline
\end{tabular}
\end{center}

At cycle $40000$ both scans give their largest sample at $\omega=0.798$, above the linear peak frequency $0.78784$. At cycle $2500$ the sample at $0.800$ was larger. This grid does not locate a global maximum.

A more serious limitation follows from the geometry of the box. In the retained spatial mode the density is $n(1+X(t)\sin(kz))$. Positivity requires $|X(t)|\leq1$, so for every observation cycle
\[
 |F A^{(N)}|\leq\frac4\pi\max_{\rm cycle}|X(t)|\leq\frac4\pi .
\]
At $F_{\rm box}$ and $\omega=0.798$ the last cycle gives about $8.98$ on the left. Even the weaker requirement that the center of mass remain in the box gives $|X|\leq\pi^2/4$ and hence $|F A^{(N)}|\leq\pi$ under the same projection. In the experiment the center of mass moved only a few percent of the box length~\cite{Cam}. Thus our illustrative parameters cease to be physically consistent at this forcing. This conclusion concerns these parameters and the assumed spatial profile.

There is also a numerical indication of several periodic states at the same forcing. At $F=0.1$, $\omega=0.7994$, shooting the full equations from $3$ different initial guesses gives the following values. The last column is the largest modulus of the eigenvalues of the period map derivative.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|r|r|r|}
\hline
Sine amplitude divided by $F$ & Energy loss divided by $\pi F^2$ & Radius\\
\hline
$15.020385$ & $15.020385$ & $0.974325$\\
$170.829091$ & $170.829091$ & $1.003078$\\
$368.071164$ & $368.071164$ & $0.999916$\\
\hline
\end{tabular}
\end{center}

We integrate $\alpha\tau\dot p^2$ independently. At tolerance $10^{-12}$ the periodicity defects are below $10^{-12}$ in maximum norm. The first and last states appear attracting and the middle one unstable. All $3$ violate the density bound.

\medskip
\noindent{\em Can a different polarization law restore the density bound?}
We can answer this question at $2$ frequencies without computing a single orbit. At the conservative frequencies $\Omega_\pm$ the first correction in Theorem 6.1 vanishes since $P(\Omega_\pm^2)=0$. The energy identity tells us on which side of the linear value the response must lie, even at large forces.

\begin{prop}
In the equations of Section $3$ allow any $C^2$ potential $\Phi$ with $\Phi'(0)=0$ and $\Phi''(0)=1$. Let $(v,w)^t$ be a real unit eigenvector of $K$ with eigenvalue $\Omega^2$. At $\omega=\Omega$ and $F\ne0$ we have
\[
 \mathcal A_F(\Omega)\geq\mathcal A_0(\Omega)
       =\frac{\tau v^2}{\alpha\Omega w^2}
\]
for every solution of period $2\pi/\Omega$.
\end{prop}

\begin{proof}
Project the mechanical equations onto $(v,w)^t$ and take the first harmonic. The acceleration and restoring force cancel, leaving $\alpha w\widehat{\dot p}=Fv$. Since $b>0$ we have $w\ne0$. Thus in
\[
 \dot p=\frac{Fv}{\alpha w}\cos(\Omega t)+u(t)
\]
the remainder $u$ is orthogonal to the first harmonic. Averaging the energy identity over a period gives
\[
 \mathcal A_F(\Omega)=\frac{\tau v^2}{\alpha\Omega w^2}
                  +\frac{2\alpha\tau}{\Omega F^2}\langle u^2\rangle .
\]
The linear periodic response has only the first harmonic, so $u=0$ in that case.
\end{proof}

For these parameters $a=c$, so $v^2=w^2$. For $F=F_{\rm box}$ the lower bounds for $F\mathcal A_F(\Omega)$ are $2.425$ at $0.8$ and $1.294$ at $1.5$. Both exceed $4/\pi\simeq1.273$, the latter by only $1.6\%$. Thus for these nominal parameters changing $\Phi$ alone cannot restore the density bound at either frequency.

The distinction between a fixed frequency and a moving peak matters here. In the weak forcing example, going from the linear limit to $F=0.01$ raises $\mathcal A_F(0.8)$ from $12.5$ to $12.500236$, while the nearby maximum falls from $31.61$ to $30.52$.

To test the proposition one would determine $\Omega_\pm$ from the linear parameters and measure the normalized absorption at these fixed frequencies. A value below the linear limit at either frequency would exclude the entire class of potentials in the proposition, provided the response is periodic and the linear parameters are unchanged.

\medskip
\noindent{\em A bound in the first harmonic approximation.}
There is a useful check on the size of the softening produced by the cubic term. Replace $\gamma^2p^5$ temporarily by $\kappa\gamma^2p^5$. For $\kappa>9/20$ the derivative of the constitutive law is bounded below by $1-9/(20\kappa)>0$. The calculations through order $F^2$ in the normalized response are unchanged.

\begin{prop}
Retain a single harmonic of the polarization and take the static limit of its relaxation factor. If $v_-$ is the lower speed in this approximation and $v_-^{(0)}$ its value at zero amplitude, then
\[
 \frac{v_-}{v_-^{(0)}}\geq\sqrt{1-\frac9{40\kappa}}
\]
for every polarization amplitude and every $\kappa>9/20$.
\end{prop}

\begin{proof}
The first harmonic coefficients of $\cos^3$ and $\cos^5$ are $3/4$ and $5/8$. Thus for a sinusoidal polarization of amplitude $P_*$ the linear coefficient $1$ in the relaxation equation is replaced by
\[
 N=1-\frac34 z+\frac58\kappa z^2\geq 1-\frac9{40\kappa},
 \qquad z=\gamma P_*^2 .
\]
Replacing $h$ by $1/N$ gives $\beta_N=BN/(N+\alpha)$, so $\beta_N/B_0\geq\min(1,N)$. The lower squared speed at a given $\beta$ is the smaller eigenvalue of
\[
 \begin{pmatrix} C & \sqrt{C(A-C)}\\ \sqrt{C(A-C)}& A-C+\beta\end{pmatrix}.
\]
This follows from its trace and determinant. The minimum of the Rayleigh quotients is nondecreasing and concave in $\beta$, and vanishes at zero. The result follows by applying concavity on $[0,B_0]$ and monotonicity above $B_0$.
\end{proof}

For $\kappa=1$ the bound is $\sqrt{31/40}$, allowing a drop of at most $12.0\%$ in this static estimate. The decrease of the fitted frequency from $0.8$ to $0.62$ reported by Singh and Mathey~\cite{SM} is about $22.5\%$. The bound is for the truncated static speed. A theorem bounding the motion of the maxima of the full driven response would require control of both the phase lag and the higher harmonics.

\medskip
\noindent{\em A test at weak forcing.}
The most direct way to test the mechanism would be to use a sequence of weak drives at one temperature and one box length. Determine the linear parameters first, and let $s_1,s_2$ be the squared frequencies of the 2 simple maxima. If both derivatives are nonzero, the model predicts
\[
 \frac{d\omega_{{\rm pk},1}/d(F^2)}{d\omega_{{\rm pk},2}/d(F^2)}
 \bigg|_{F=0}
 =
 \frac{\sqrt{s_1}Z(s_1)D(s_2)H'(s_2)}
      {\sqrt{s_2}Z(s_2)D(s_1)H'(s_1)} .
\]
The unknown $\gamma$ cancels, as does a common calibration factor for the force. For the separated peaks of Section 9 with $\alpha=0.1$ and $\tau=1$ the ratio is about $-5.26$. A disagreement in sign would already rule out this explanation for those peaks. 

A bound on the magnitude of $\gamma$ would require an error bar and a comparison at fixed wave number and temperature. For example, let $S$ be the derivative of one peak frequency at $F=0$ with respect to $F^2$ for $\gamma=1$, and take $S\ne0$. For fixed linear parameters, the small drive expansion has the form $\omega_{\rm pk}=\varphi(\gamma F^2)$ with $\varphi'(0)=S$. Hence for sufficiently small $\gamma F_i^2$,
\[
 |\omega_{\rm pk}(F_2^2)-\omega_{\rm pk}(F_1^2)|
 \geq \frac{|S|}{2}\gamma|F_2^2-F_1^2|.
\]
This follows by continuity of the derivative and the mean value theorem. An upper error tolerance for the left side would then give an upper bound on the dimensionless $\gamma$. The reported variation of the force by a factor of $3$, with several box lengths, does not by itself supply these inputs.

We can now answer the question of the introduction. The same polarization law can produce the appearance and subsequent separation of the peaks, even for arbitrarily small relaxation strength. Whether it accounts for the size of the shifts in the simulations remains open. Proposition 10.1 gives a way to exclude unsuitable linear parameters before choosing the nonlinear terms.

\medskip
\noindent{\em Computations.}
The accompanying programs use Python with NumPy, SciPy and SymPy. The script \texttt{checks.py} checks the correlation, polynomial identities and gas scales, \texttt{recovery.py} performs the $6$-frequency reconstruction and \texttt{pairs.py} solves the radial equations. The script \texttt{weakfold.py} checks the small coupling factorization. The script \texttt{shoot.py} locates the peaks and checks Proposition 10.1. The other periodic integrations use \texttt{fold\_check.py}, \texttt{drive.py} and \texttt{branches.py}. The script \texttt{force.py} compiles a short C99 routine for the long integrations from rest. The plots are generated by \texttt{figures.py}.

\end{document}